\documentclass[a4paper,11pt,reqno,oneside]{amsart}
\usepackage{mathtools,amssymb,booktabs,microtype}
\usepackage[a4paper,textwidth=155mm,textheight=238mm,headheight=14pt,headsep=7mm,footskip=11mm,centering]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{navy}{HTML}{173F59}
\definecolor{teal}{HTML}{006D70}
\definecolor{rust}{HTML}{A34822}
\usepackage[unicode,colorlinks,linkcolor=navy,citecolor=teal,urlcolor=navy]{hyperref}
\hypersetup{pdftitle={A Sharp Oler Inequality and the Strong Kepler Conjecture in \(\mathbb{R}^3\)},
 pdfsubject={Finite sphere packings and boundary terms.},
 pdfkeywords={sphere packing, Oler inequality, Marchal cells, convex bodies}}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\RR}{\mathbb R^3}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\HH}{\mathcal H^2}
\newcommand{\U}{\mathcal U}
\newcommand{\A}{\mathcal A}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\res}{\mathbin{\vrule height 1.35ex depth 0pt width .08ex\vrule height .08ex depth 0pt width .65ex}}
\newcommand{\proj}{\operatorname{pr}}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\olB}{\overline B}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\texttt{doi:\,#1}}}
\newcommand{\eqs}[2]{\eqref{#1}--\eqref{#2}}

\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks[1]
\tikzset{edge/.style={draw=navy,line width=.75pt},
  point/.style={circle,fill=navy,inner sep=1.65pt},
  guide/.style={gray!75,thin,densely dashed},
  lab/.style={font=\small},arr/.style={-{Stealth[length=1.9mm]},line width=.7pt}}
\begin{document}
\title{A Sharp Oler Inequality and the Strong Kepler Conjecture in \(\mathbb{R}^3\)}
\date{December 17 2026}
\author{Zihan Liu\\Capital Normal University}
\begin{abstract}
We derive a sharp Oler inequality from a finite local balance. For any convex body \(K\subset\mathbb R^3\), the maximum size \(N_K(t)\) of a unit-separated set in \(tK\) satisfies

\[
N_K(t)\le\sqrt{2}\,V(K)t^3
+\frac{S(K)}{\sqrt{3}}t^2
+O_K(t^{\frac{5}{3}}).
\]

For polytopes the remainder is \(O_K(t)\). A regular tetrahedron shows that the surface coefficient and the order of the polytope remainder are sharp. The same balance yields a quantitative form of Bezdek’s strong Kepler conjecture. For \(N\ge2\) congruent balls packed inside a ball in \(\mathbb R^3\), the occupied volume fraction \(\delta\) satisfies

\[
\frac{\pi}{\sqrt{18}}-\delta>
\frac{\pi}{\sqrt{18}\,(500N^{\frac{1}{3}}+1)}.
\]

Our proposed proof of the balance transfers Hales’s cell inequalities to finite packings, one truncated Voronoi face at a time.
\end{abstract}
\maketitle
\section{The problem and the proposed bound}\label{sec:intro}
Let $V$ and $S$ denote volume and surface area. A set is
\emph{unit separated} if distinct points have distance at least one.
For a compact convex set $K\subset\RR$ with nonempty interior, put
\[
 N_K(t)=\max\{\#X:X\subset tK,\ X\text{ unit separated}\},\qquad
 \rho=\sqrt2,\qquad M=\frac{1}{\sqrt3}.
\]
Only the ball \emph{centers} must lie in $tK$, and they may lie on its boundary.

Oler's planar inequality \cite{Oler,OlerFinite,FG} bounds the number of such
centers in a planar convex body of area $A$ and perimeter $P$ by
$\frac{2}{\sqrt3}A+\frac{1}{2} P+1$. The Kepler density
$\frac{\pi}{\sqrt{18}}$ corresponds to $\rho$ centers per unit volume in
space \cite{Hales2005,Hales,Flyspeck}. We ask how large the excess over the
volume term can be when the centers can rearrange freely near the
boundary. Our proposed bound has surface coefficient equal to half
the optimal planar number density \cite{SegreMahler}.

\begin{theorem}[Quantitative upper bound]\label{thm:main}
For every fixed convex body $K\subset\RR$ and $t\ge1$,
\begin{equation}\label{eq:main}
 N_K(t)\le \sqrt2\,V(K)t^3+\frac{S(K)}{\sqrt3}\,t^2+O_K(t^{\frac{5}{3}}).
\end{equation}
The implied constant can be chosen uniformly when, up to translation,
$K$ contains a ball of radius $r$ and is contained in a concentric
ball of radius $r'$ for fixed $0<r<r'$. For every fixed convex
polytope $K$ one has
\begin{equation}\label{eq:poly}
 N_K(t)\le \sqrt2\,V(K)t^3+\frac{S(K)}{\sqrt3}\,t^2+O_K(t).
\end{equation}
\end{theorem}

\smallskip
\noindent\textbf{Strong Kepler conjecture} (K.~Bezdek \cite{Bezdek}).
\emph{Let $D$ be a ball in $\RR$, $\mathbb S^3$ or $\mathbb H^3$, of radius
less than $\frac{\pi}{2}$ in the spherical case. If $D$ contains $N\ge2$ congruent balls
with pairwise disjoint interiors, they occupy a fraction $\delta<\frac{\pi}{\sqrt{18}}$ of its volume.}

\begin{theorem}[Euclidean strong Kepler bound, Section~\ref{sec:strong-kepler}]\label{thm:strong-kepler}
For every such packing in $\RR$,
\[
 \delta<\frac{\pi}{\sqrt{18}}\,
 \frac{1}{1+\frac{1}{500N^{\frac{1}{3}}}}<\frac{\pi}{\sqrt{18}}.
\]
\end{theorem}

\begin{example}[Sharpness]\label{ex:sharp}
Choose three unit vectors $v_i$ with $v_i\cdot v_j=\frac{1}{2}$ for
$i\ne j$. The tetrahedron $K=\conv\{0,v_1,v_2,v_3\}$ has
$V(K)=\frac{\sqrt2}{12}$ and $S(K)=\sqrt3$. For positive integers $m$,
take the points $\sum_i n_i v_i$ with $n_i\in\mathbb Z_{\ge0}$ and
$\sum_i n_i\le m$. For an integer difference vector $k\ne0$ the
squared distance is
$\frac{1}{2}\big(\sum_i k_i^2+(\sum_i k_i)^2\big)\ge1$. Thus
\begin{equation}\label{eq:sharp}
 N_K(m)\ge\binom{m+3}{3}
 =\frac{m^3}{6}+m^2+\frac{11m}{6}+1.
\end{equation}
The first two terms equal the two displayed terms in \eqref{eq:poly}.
In particular even the order of the polytope remainder cannot in
general be reduced to $o(t)$.
\end{example}

Thus, writing the supremum over all fixed three-dimensional convex
bodies, the assertion about sharpness takes the precise form
\begin{equation}\label{eq:optimum}
 \sup_K\limsup_{t\to\infty}
 \frac{N_K(t)-\rho V(K)t^3}{S(K)t^2}=M.
\end{equation}
The example makes no assertion of finite-scale optimality. We do
not claim an optimal exponent for the remainder in \eqref{eq:main}.

\subsection*{Related results and the role of the lattice hypothesis}
\emph{Finite packings.}
A comparison with the parameter introduced in the study of finite
packings \cite{BHW} illustrates the size of the boundary term.
Let $B$ denote the closed unit ball, $C=\frac{B}{2}$ and $P=\conv X$.
Since $C-C=2C$, the parametric density estimate
\cite[Eq.~(3.1), Thm.~6.1]{HW} with parameter $2$ gives
\[
 \frac{\#X\,V(C)}{V(P+B)}\le\frac{\pi}{\sqrt{18}}.
\]
By inclusion and the Steiner formula \cite[Sec.~4.2]{Schneider} this yields
\[
 \#X\le\rho V(tK+B)
   =\rho V(K)t^3+\rho S(K)t^2+O_K(t).
\]
This argument controls arbitrary configurations, with a surface
coefficient $\sqrt6$ times that in \eqref{eq:main}. Other formulations
have different boundary terms. Scharf \cite[Thm.~5]{Scharf} estimates
the occupied volume fraction in a spherical window. A ball cut by the
window contributes only part of its volume. In the container problem
of Sch\"urmann \cite{Schu} entire balls must fit inside. For best
separation and limiting distributions on rectifiable sets see
Borodachov, Hardin and Saff \cite{BHS}.

\smallskip
\noindent\emph{Lattice counts.}
Betke and B\"or\"oczky \cite[Thms.~A, B and Cor.~C]{BB} give a
closer comparison. For a fixed full-rank lattice $\Lambda$, let
$G_\Lambda(D)=\#(\Lambda\cap D)$ and let $F_K(v)$ be the exposed face
with outer normal $v$. In dimension three their estimate reads
\begin{align*}
 \left|G_\Lambda(tK)-\frac{V(K)t^3}{\det\Lambda}\right|
    &\le \frac{1}{2} S_\Lambda(K)t^2+o(t^2),\\
 S_\Lambda(K)&=\sum_{v\in\Lambda^*\ {\rm primitive}}
       \frac{\HH(F_K(v))}{\det(\Lambda\cap v^\perp)} .
\end{align*}
Here the denominator in the sum is a planar covolume. If the shortest
nonzero lattice vector has length at least one, the space and plane
packing bounds give $\frac{1}{\det\Lambda}\le\rho$ and
$\frac{1}{\det(\Lambda\cap v^\perp)}\le 2M$. The faces in the sum have total
area at most $S(K)$. Thus the same coefficient $M$ follows for
lattice configurations.

For a fixed packing lattice one can even use the remainder
$O_{K,\Lambda}(t)$ in this one-sided bound for every $K$.
Here is the deduction. If $\frac{1}{2} S_\Lambda(K)<MS(K)$, the strict
gap absorbs the $o(t^2)$ in the lattice estimate. Otherwise almost
all of $\partial K$ must lie on faces with
$\det(\Lambda\cap v^\perp)=\frac{\sqrt3}{2}$. There are only finitely many
such primitive $v$, since
\[
 \det(\Lambda\cap v^\perp)=|v|\det\Lambda .
\]
Indeed the parallel lattice planes have spacing $\frac{1}{|v|}$ by
primitivity. The finite union of the corresponding closed faces
covers the whole boundary, since every nonempty relatively open
boundary patch has positive area. Hence $K$ is the intersection of
the corresponding supporting half-spaces, as is seen by following
rays from an interior point. It is a polytope with all facet normals
parallel to dual lattice vectors. Theorem~A of \cite{BB} now gives
the linear remainder. This deduction uses the larger surface term
$MS(K)$ whenever the lattice-specific coefficient is smaller.
It is therefore consistent with the sharpness examples for the
lattice-specific error in \cite[Sec.~6]{BB}.

In fact the lattice comparison at order $o(t^2)$ survives optimization
over translated packing lattices. We include the reduction to clarify
the scope of the earlier estimate. Suppose a sequence of translated
lattices violates the surface bound by at least $\eps t_j^2$ with
$t_j\to\infty$. Their counts in $t_jK$ are then at least $c_Kt_j^3$.
Partition space into cubes of a fixed large side $L$. If the points
in each cube are coplanar, separation gives $O(L^2)$ points per cube,
hence $O_K(\frac{t_j^3}{L})$ points for $t_j\ge L$, a contradiction for large
$L$. Four affinely independent points in one cube give three bounded
independent lattice differences, the columns of a matrix $B_j$.
Since $\det\Lambda_j\ge\frac{1}{\rho}$, both $|\det B_j|^{-1}$ and the index
$[\Lambda_j:B_j\mathbb Z^3]$ are bounded. Pass to a subsequence with
$B_j\to B_0$ invertible and $B_j^{-1}\Lambda_j=\Gamma$ fixed.
Indeed, a superlattice of $\mathbb Z^3$ of index $m$ is contained in
$m^{-1}\mathbb Z^3$, giving only finitely many choices for bounded $m$.

Now $\Lambda_j=A_j\Lambda$ with $A_j=B_j B_0^{-1}\to I$ and
$\Lambda=B_0\Gamma$ unit separated. The translations $a_j$ can be
taken bounded modulo $B_j\mathbb Z^3$. Apply Theorem~B of \cite{BB}
to $\Lambda$ and $Q_j=A_j^{-1}(K-\frac{a_j}{t_j})\to K$. The count becomes
$G_\Lambda(t_jQ_j)$, its volume term is $\frac{t_j^3 V(K)}{\det\Lambda_j}$,
and the limiting surface coefficient is at most $MS(K)$. This
contradicts the assumed excess.

The same compactness argument gives a strict gap for a nonpolytopal
$K$. Indeed, along any sequence attaining the coefficient $MS(K)$,
the limiting lattice must satisfy $\frac{1}{\det\Lambda}=\rho$ by the volume
term and $\frac{1}{2} S_\Lambda(K)=MS(K)$ by Theorem~B. The latter
would force $K$ to be a polytope as just shown. Consequently, for
a fixed nonpolytopal $K$ some $\eta_K>0$ satisfies
\[
 \sup_{\Lambda,a}\#\big((a+\Lambda)\cap tK\big)
 \le \rho V(K)t^3+\big(MS(K)-\eta_K\big)t^2
 \quad\text{for all sufficiently large }t ,
\]
where the supremum runs over unit-separated lattices and their
translations. This restriction to one packing lattice for the
entire configuration is essential to the reduction. Whether a
strict gap holds for arbitrary configurations in such a body is
a separate question.

\smallskip
\noindent\emph{Boundary centers.}
Scholl, Sch\"urmann and Wills \cite[Thm.~2.1]{SSW} count the centers
on $\partial P$. Rescaling their unit balls to radius $\frac{1}{2}$ gives
\[
 \#(X\cap\partial P)\le 2+2M S(P)
\]
when every normalized exterior angle at a vertex is at most $\frac{5}{12}$.
Their lattice version dispenses with this angle condition. A center
on $\partial P$ need not be close to $\partial(tK)$, and a center in
the shallow layer of $tK$ need not be on $\partial P$. The factor
$2M$ will reappear in our necessary condition for equality for that
layer. To our knowledge the sharp surface bound for arbitrary
unit-separated configurations in every fixed convex body has not
previously been established.

\subsection*{Why reflection needs a correction}
Suppose a packing lies above a plane. Across that plane we can reflect
every point at height at least $\frac{1}{2}$ while retaining all the original
points. The remaining points form a shallow layer. Charging half a unit
to each shallow point would give the desired coefficient if the layer
had at most $\frac{2}{\sqrt3}$ points per unit area. This fails even for
parallel rows. Indeed, the points
\[
 \left(k+\frac{j}{2},\ \frac{j\sqrt{11}}{4},\
                \frac{j\bmod 2}{4}\right),\qquad k,j\in\mathbb Z,
\]
are unit separated. Adjacent rows have minimum squared distance
$\frac{1}{4}+\frac{11}{16}+\frac{1}{16}=1$, yet their projected number
density is $\frac{4}{\sqrt{11}}>\frac{2}{\sqrt3}$.

Our argument assigns a smaller planar weight $W(z)$ to a point
of positive height $z$. Two estimates must then match. The projected
weights must satisfy the planar density bound. The missing weight
$1-W(z)$ must be paid for by a loss of density in the reflected
packing. A useful feature of reflection is that the open balls of
radius $\frac{1}{2}$ about the omitted copies are disjoint.

\subsection*{Structure and status of the argument}
We state the finite local balance used in the proof as
Proposition~\ref{prop:balance}. Sections~\ref{sec:reflection}--\ref{sec:global}
derive Theorem~\ref{thm:main} from that proposition.
Section~\ref{sec:harm} gives quantitative stability estimates,
including counts on arbitrary convex subsets of a facet.
Sections~\ref{sec:cells}--\ref{sec:balanceproof} give the proposed
derivation of the proposition from the saturated cell estimates
in \cite{Hales}. The transfer in Lemmas~\ref{lem:protect}
and~\ref{lem:transfer} is part of the present argument and requires
independent scrutiny. The formal verification of the Kepler theorem \cite{Flyspeck}
does not cover this transfer or the boundary argument here.

\section{A finite local balance}\label{sec:balance}
Write $B_r(p)$ and $\olB_r(p)$ for open and closed Euclidean balls.
Let $\lambda$ denote Lebesgue measure in $\RR$ and $\HH$ ordinary
surface measure. The restriction of a measure $\nu$ to a Borel set $E$
is written $\nu\res E$. For a finite unit-separated $Y$ put
\begin{equation}\label{eq:U}
 \mu_Y=\sum_{p\in Y}\delta_p,\qquad
 R=\frac{1}{\sqrt2},\qquad
 \U_Y=\bigcup_{p\in Y}\olB_R(p).
\end{equation}
The radius $R$ is the truncation radius in the local decomposition.
The balls in \eqref{eq:U} can overlap. For the corresponding outer
parallel domains see \cite[Def.~1]{BL}. For $l\ge1$ put
\[
 f(l)=\frac{(1.26-l)_+}{0.26},\qquad
 \kappa_Y(p)=12-\sum_{q\in Y\setminus\{p\}} f(|p-q|),
 \qquad s_+=\max\{s,0\}.
\]
The weighted kissing bound of Hales \cite[Lemma~6.95, Eq.~(6.96)]{Hales}
gives $\kappa_Y(p)\ge0$. For a finite set this follows by extending it
to a maximal unit-separated set and then removing the added points.
Define
\begin{align}
 \omega_0&=3\arccos\frac{1}{3}-\pi,&
 b&=\frac{6\omega_0-\pi}{3(4\pi-20\omega_0)},&
 A_0&=1+12b,\label{eq:const}\\
 \tau&=\frac{\frac{\rho R^3}{3}-\frac{A_0}{4\pi}}{R^2},&
 b&>0.03594,& \tau&>0.10553.\label{eq:tau}
\end{align}
Terminating decimals denote exact rationals throughout. The appendix
gives reproducible bounds for these constants and for the comparisons
in the proof of Lemma~\ref{lem:comp}.

\begin{proposition}[Finite local balance]\label{prop:balance}
There is an absolute $r_0>1$ with the following property. For every
finite unit-separated $Y\subset\RR$ there are a nonnegative locally
finite measure $\Delta_Y$ and finitely many signed measures $\nu_i$,
with location marks $c_i$, such that on every bounded Borel set
\begin{align}
 \mu_Y-\rho\lambda+\Delta_Y&=\sum_i\nu_i,
       &\nu_i(\RR)&=0,\label{eq:balance}\\
 \Delta_Y&\ge b\sum_{p\in Y}\kappa_Y(p)\delta_p+
 \rho\lambda\res\U_Y^c+\tau\HH\res\partial\U_Y .
 \notag
\end{align}
In particular the three measures on the last line may be used
simultaneously. Each $\nu_i$ is supported in $B_{r_0}(c_i)$.
The total variation of each term and the number of marks in a unit
ball are bounded by absolute constants. The construction commutes
with Euclidean isometries, including reflections. If two sets agree
in the $r_0$-neighborhood of a region, their marked terms with marks in
that region agree, with multiplicities.
\end{proposition}

The measure $\Delta_Y$ records the losses used below. The signed terms
carry information across a cut. For every Borel set $F$, a term
$\nu_i(F)$ vanishes if its supporting ball is wholly inside or wholly
outside $F$. Keeping its sign allows us to use the same term at the
corresponding cut after reflection.

\section{Reflection and the allocation of contact deficits}\label{sec:reflection}
Take a finite unit-separated $X\subset\{(y,z)\in\R^2\times\R:z\ge0\}$.
Use $p=(y_p,z_p)$, $\proj p=y_p$ and $T(y,z)=(y,-z)$. Define
\begin{equation}\label{eq:reflect}
 P=\{p\in X:z_p<\frac{1}{2}\},\qquad G=X\setminus P,\qquad
 Y=X\cup TG .
\end{equation}
We call points of $P$ shallow and those of $G$ deep. For distinct
originals $p,q$, the identity
\[
 |p-Tq|^2=|p-q|^2+4z_p z_q
\]
excludes a conflict, and $|q-Tq|=2z_q\ge1$ when $q\in G$.
Thus $Y$ is unit separated, including at the threshold (Figure~\ref{fig:reflection}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.32cm,y=2.32cm,lab]
 \fill[navy!3] (-.6,0) rectangle (4.32,1.36);
 \draw[edge] (-.6,0)--(4.32,0) node[right] {$z=0$};
 \draw[guide] (-.6,.5)--(4.32,.5) node[right,black] {$z=\frac{1}{2}$};
 \foreach \x/\z in {0/.43,1.07/.19,3.64/.37}{
  \filldraw[fill=teal!8,draw=teal,dashed] (\x,-\z) circle[radius=.5];
  \draw[guide] (\x,-\z)--(\x,\z);
  \node[point] at (\x,\z){};
  \draw[teal,fill=white,thick] (\x,-\z) circle[radius=.035];
 }
 \foreach \x/\z in {1.72/1.1,2.67/.69}{
  \draw[guide] (\x,-\z)--(\x,\z);
  \node[point] at (\x,\z){};
  \node[point,fill=rust] at (\x,-\z){};
 }
 \node[above left] at (0,.43) {$p$};
 \node[below left,teal] at (0,-.43) {$h_p$};
 \node[above] at (1.72,1.1) {$q$};
 \node[below,rust] at (1.72,-1.1) {$Tq$};
 \draw[teal,arr] (.60,-1.16) node[right] {$B_{\frac{1}{2}}(h_p)$}--(.36,-.77);
 \node[right,navy] at (2.89,1.03) {originals};
 \node[below right,rust] at (2.6,-.88) {reflected deep points};
\end{tikzpicture}
\caption{A section perpendicular to the reflecting plane. Filled dots are
centers of $Y$. Open dots mark omitted copies. Each shaded ball is a
region in which one shallow point can use the uncovered volume and
exposed area. The entire shaded ball need not be empty.}
\label{fig:reflection}
\end{figure}

For $p\in P$ set $h_p=Tp$ and $B_p=B_{\frac{1}{2}}(h_p)$. Write
$\U=\U_Y$. The geometric quantity assigned to $p$ is
\begin{equation}\label{eq:Ep}
 E_p=\rho\lambda(B_p\setminus\U)+\tau\HH(B_p\cap\partial\U).
\end{equation}
Every center of $Y$ other than $p$ is at distance at least one from
$h_p$. The center $p$ is at distance $2z_p$. Since the $h_p$ are unit
separated, the open balls $B_p$ are disjoint.

\subsection{Pairing the two copies of a deep point}
For $p\in P$ define
\[
 H_p=\sum_{v\in P\setminus\{p\}}f(|p-v|),\qquad
 U_p=\sum_{q\in G}f(|p-q|),\qquad
 V_p=\sum_{q\in G}f(|p-Tq|).
\]
The contributions of $G\cup TG$ to the contact sums at $q$ and $Tq$
agree by reflection. In particular, for $q\in G$,
\begin{equation}\label{eq:pair}
 \kappa_Y(Tq)-\kappa_Y(q)
 =\sum_{p\in P}\big(f(|p-q|)-f(|p-Tq|)\big)\ge0.
\end{equation}
Each summand is nonnegative. Assign the summand indexed by $p$ to
that shallow point, together with its own $\kappa_Y(p)$. The resulting
quantity, in the units of Proposition~\ref{prop:balance}, is
\begin{equation}\label{eq:Cp}
 C_p=b\big(\kappa_Y(p)+U_p-V_p\big)=b(12-H_p-2V_p).
\end{equation}

\begin{lemma}[No repeated use of a deficit]\label{lem:allocation}
Let $P'\subset P$. If a Borel set $J$ contains every $p\in P'$, every
$B_p$ with $p\in P'$, and every $Tq$ with $q\in G$ and
$|p-q|<1.26$ for some $p\in P'$, then
\[
 \Delta_Y(J)\ge\sum_{p\in P'}(C_p+E_p).
\]
\end{lemma}
\begin{proof}
For each $q$ the sum of its assigned terms in \eqref{eq:pair} is at
most $\kappa_Y(Tq)$, because $\kappa_Y(q)\ge0$. The other contact
terms are at distinct original shallow points. The open balls in
\eqref{eq:Ep} are disjoint. Apply the measure inequality in
Proposition~\ref{prop:balance} and add the three bounds.
\end{proof}

\subsection{An angular estimate}
We first record a planar separation bound. Suppose two vectors have
lengths in $[\delta,L]$, their endpoints are at distance at least
$\delta$ from each other, and
$\frac{L}{\delta}\le\frac{1+\sqrt5}{2}$. The angle between them is at least
\begin{equation}\label{eq:angle}
 \alpha_\delta(L)=2\arcsin\frac{\delta}{2L}.
\end{equation}
Indeed, for lengths $r,s$ the cosine is at most
$\frac{r^2+s^2-\delta^2}{2rs}$. The latter is convex in each variable
on the indicated square, so its maximum is achieved at a corner.
The restriction on $\frac{L}{\delta}$ makes $(L,L)$ a maximizing corner.

\begin{lemma}[Weighted neighbors in a half-unit slab]\label{lem:seven}
For every shallow point $p$, one has $H_p\le6.6$.
\end{lemma}
\begin{proof}
The projections of shallow points are $\delta$-separated, where
$\delta=\frac{\sqrt3}{2}$. List the $m$ positive-weight shallow neighbors
$v_i$ of $p$ in cyclic order about $y_p$. Write
$\epsilon_i=|v_i-p|-1$ with indices modulo $m$. Then
$H_p=m-\sum_i\frac{\epsilon_i}{0.26}$. The assertion is immediate for
$m\le6$.

For $m\ge8$ both projected radii of the $i$th gap are at most
$L_i=\min\{1.26,1+\epsilon_i+\epsilon_{i+1}\}$. Use \eqref{eq:angle}
and
\[
 \alpha_\delta(1)>0.895,\qquad
 |\alpha_\delta'(L)|=\frac{\delta}{L\sqrt{L^2-\frac{\delta^2}{4}}}
 \le2\sqrt{\frac{3}{13}}<0.961\qquad(L\ge1).
\]
Summing the gap bounds gives $2\pi\ge0.895m-1.922\sum_i\epsilon_i$.
Thus
\[
 H_p\le m-\frac{0.895m-2\pi}{1.922\cdot0.26}<6.25,
\]
since the right side decreases with $m$ and is below $6.25$ at eight.

Suppose $m=7$ and $H_p>6.6$. Then $\sum_i\epsilon_i<0.104$.
For consecutive neighbors let $r,s$ be their distances from $p$,
$U,V$ the corresponding unit vectors, and $E=r+s-2$. Separation gives
\[
 U\cdot V\le\frac{r^2+s^2-1}{2rs}\le\frac{1+E}{2},
\]
where the second inequality follows by expanding
$(r-1)(s-1)(r+s+1)\ge0$. Both vertical components $u,v$ of $U,V$
belong to $[-z_p,\frac{1}{2}-z_p]$, since normalization divides by a length
at least one and the interval contains zero. Hence $|u-v|\le\frac{1}{2}$,
$-\frac{1}{16}\le uv\le\frac{1}{4}$, and $D_0=\sqrt{(1-u^2)(1-v^2)}\ge\frac{3}{4}$.
Now
\begin{align*}
 9D_0^2-25\left(\frac{1}{2}-uv\right)^2
 &=\frac{11}{4}-9(u-v)^2+7uv-16u^2v^2\\
 &\ge\left(\frac{1}{2}-uv\right)(1+16uv)\ge0.
\end{align*}
The cosine of the projected angle is at most
$\frac{\frac{1}{2}-uv+\frac{E}{2}}{D_0}\le\frac{3}{5}+\frac{2E}{3}$. On $[0,0.104]$ the function
$\arccos(\frac{3}{5}+\frac{2E}{3})$ starts above $0.927$ and has derivative of
absolute value less than $0.94$. Each cyclic gap is at least the
corresponding smaller angle, even for a gap larger than $\pi$. Hence
\[
 2\pi\ge 7(0.927)-2(0.94)\sum_i\epsilon_i
     >6.29348>2\pi ,
\]
a contradiction.
\end{proof}

\begin{lemma}[Contact loss as a function of height]\label{lem:ratio}
For $F(z)=f(\sqrt{1+2z})$ and $z=z_p$ one has
\begin{equation}\label{eq:ratio}
 C_p\ge 5.4b\,\frac{1-F(z)}{1+F(z)}.
\end{equation}
\end{lemma}
\begin{proof}
For $l\ge1$ we have $f(\sqrt{l^2+2z})\le F(z)f(l)$. In fact, where
both weights are positive, put $v=\sqrt{l^2+2z}$. The derivative
of their ratio with respect to $l$ is
\[
 \frac{(v-l)(1.26-v-l)}{v(1.26-l)^2}\le0.
\]
At $l=1$ the ratio is $F(z)$, and the cases of vanishing weights follow
by monotonicity of $f$. Since $z_q\ge\frac{1}{2}$ for $q\in G$,
$|p-Tq|^2\ge|p-q|^2+2z$, giving $V_p\le F(z)U_p$. Also
$U_p+V_p\le12-H_p$ by the weighted kissing bound at $p$. Thus
\[
 V_p\le \frac{F(z)}{1+F(z)}(12-H_p).
\]
Substitute in \eqref{eq:Cp} and apply Lemma~\ref{lem:seven}.
\end{proof}

\section{A planar bound with height-dependent weights}\label{sec:projection}
For $0\le z\le\frac{1}{2}$ define
\begin{align}
 d(z)&=\sqrt{1-z^2},\qquad r(z)=2d(z)-1,\label{eq:r}\\
 \eta(z)&=\min\left\{1,\frac{(z-0.391)_+}{0.009}\right\},&
 W(z)&=r(z)^2-0.004\,\eta(z).\label{eq:W}
\end{align}
Here $W$ is positive, continuous and nonincreasing, with $W(0)=1$.
The small correction for the upper part of the layer allows for
polygons with fewer than six sides in a planar subdivision.

\begin{proposition}[Projected weight]\label{prop:planar}
Let $Q$ be a closed disk or convex polygon in $\R^2$ of area $|Q|$
and perimeter $\ell(Q)$. For any finite unit-separated set of points
$(y_i,z_i)$ in $Q\times[0,\frac{1}{2}]$,
\begin{equation}\label{eq:projection}
 \sum_i W(z_i)\le 2M|Q|+O(\ell(Q)+1)
\end{equation}
with an absolute implied constant.
\end{proposition}

\begin{proof}
Extend the set maximally by points of height zero in the entire plane.
This auxiliary extension is used only in this proof. Maximality
implies that every planar location is within horizontal distance one
of a projection. The projections are still $\frac{\sqrt3}{2}$-separated.
Set
\[
 w(z)=d(z)(1-d(z)).
\]
Partition the plane into cells by minimizing $|y-y_i|^2+w(z_i)$
(cf.~the power diagram construction in \cite{Aurenhammer}).
The common upper bound $1+\max w<4$ for the minimum shows that
the cell of $i$ is contained in the disk of radius two about $y_i$.
Only a bounded number of other centers can determine its sides.

\smallskip
\noindent\emph{An inscribed disk.}
For heights $z,v$ and horizontal separation $l$, the signed distance
from the first projection to the bisector, positive on the side of
the first cell, is
\begin{equation}\label{eq:power}
 \frac{1}{2}\left(l+\frac{w(v)-w(z)}{l}\right).
\end{equation}
If $v\le z$, then $l\ge d(z)$ and the expression in parentheses is
at least $d(z)-\frac{w(z)}{d(z)}=r(z)$. If $v\ge z$, then
\[
 w(0)=0,\qquad w''(x)=2-\frac{1}{(1-x^2)\sqrt{1-x^2}}>0
 \quad\left(0\le x\le\frac{1}{2}\right).
\]
Hence $w(v)-w(z)\ge w(v-z)$. Writing $a=d(v-z)$, we have
$l\ge a>\frac{1}{2}$ and
\[
 l+\frac{a(1-a)}{l}-1=\frac{(l-a)(l+a-1)}{l}\ge0.
\]
Thus the cell contains the disk of radius $\frac{r(z)}{2}$ about
its own projection. In particular every site has a cell with
nonempty interior.

\smallskip
\noindent\emph{Removing the dependence on the number of sides.}
For $m\ge3$ write $B(m)=m\tan\frac{\pi}{m}$. An $m$-gon
containing a disk of radius $\frac{r}{2}$ about the site
has area at least $\frac{1}{4} B(m)r^2$. To see this, move each
supporting line inwards until tangent to the disk. For successive
outward normals with gaps $\theta_j\in(0,\pi)$, the new area is
$\frac{r^2}{4}\sum_j\tan\frac{\theta_j}{2}$. Use convexity and
$\sum_j\theta_j=2\pi$. The function $B$ is decreasing and convex
on $[3,\infty)$, as follows by differentiation. We claim that
\begin{equation}\label{eq:polygon}
 B(m)r(z)^2\ge 2\sqrt3\,W(z)+0.094(6-m).
\end{equation}
For $m\ge6$ this follows from $B(6)=2\sqrt3$,
$B(6)-B(7)<0.094$, and $r^2\le1$. For $m<6$ use
\[
 \big(B(5)-B(6)\big)r(0.4)^2>0.094,\qquad
 \big(B(5)-B(6)\big)r(0.5)^2>0.090.
\]
The first bound suffices for $z\le0.4$. For larger $z$, the possible
shortfall is at most $3\cdot0.004$, while
$2\sqrt3\,(r^2-W)=2\sqrt3\cdot0.004$.

\smallskip
\noindent\emph{Summation.}
Join sites of cells sharing a positive-length side. This gives a
simple planar graph, drawn by joining the sites through interior
points of the common sides. Neighbors have horizontal separation at
most four, so degrees are uniformly bounded. Among the $n$ sites in
$Q$, including added sites, internal adjacencies contribute at most
$6n$ to the degree sum. Edges to other sites contribute
$O(\ell(Q)+1)$ since their interior endpoints lie in a strip of width
four along the boundary. This strip can be covered by $O(\ell(Q)+1)$
unit disks. The cells being summed lie in the outer parallel set of
radius two, of area $|Q|+2\ell(Q)+4\pi$. Thus \eqref{eq:polygon}
gives
\[
 \frac{\sqrt3}{2}\sum_{y_i\in Q}W(z_i)
 \le |Q|+O(\ell(Q)+1).
\]
Dropping the added sites proves \eqref{eq:projection}.
\end{proof}

\begin{corollary}[Spatial weights and cuts]\label{cor:spatial}
Let $Q$ be any bounded Borel subset of the plane whose boundary is
covered by $k\ge1$ rectifiable curves of total length $b_Q$.
Let $0\le g\le1$ on $Q$ with Lipschitz constant $A$. Under the
separation and height assumptions of Proposition~\ref{prop:planar},
\begin{equation}\label{eq:spatial}
 \sum_i g(y_i) W(z_i)
 \le 2M\int_Q g(y)\dd y+O\big(b_Q+k+A|Q|\big).
\end{equation}
The implied constant is absolute.
\end{corollary}
\begin{proof}
Use the same extended set and cells. Every fixed-width neighborhood
of $\partial Q$ is covered by $O(b_Q+k)$ unit disks, by subdividing
the curves into pieces of length at most one. The constant here
may depend on the fixed width. Thus $O(b_Q+k)$ sites in $Q$ lie
within four of the boundary. By separation the remaining sites
number $O(|Q|)$, using disjoint disks of radius $\frac{1}{4}$ inside $Q$.

Set $g_i=g(y_i)$ in $Q$ and $g_i=0$ elsewhere. If $m_i$ is the
number of sides of cell $i$, planarity gives
\[
 \sum_i m_i g_i
 =2\sum_{i\sim j}\min(g_i,g_j)+\sum_{i\sim j}|g_i-g_j|
 \le 6\sum_i g_i+O(b_Q+k+A|Q|).
\]
Each unordered adjacency is counted once. For the first sum,
integrate the edge count of the induced graph on $\{i:g_i>s\}$
over $0<s<1$. For the second, each edge away from the boundary
with a nonzero weight has both sites in $Q$ and costs at most $4A$.
Edges incident to the boundary strip cost at most one each.

For a cell $C_i$ with $y_i\in Q$ and
$\dist(y_i,\partial Q)>4$, we have $C_i\subset Q$ and
$g_i|C_i|\le\int_{C_i}g+2A|C_i|$. The boundary cells contribute
$O(b_Q+k)$ to the weighted area. Multiply \eqref{eq:polygon} by
$g_i$, sum as above, and drop the added sites.
\end{proof}

\section{Volume and exposed area near an omitted copy}\label{sec:holes}
We bound the price of a missing reflection at every height.
The term linear in the height will also control near equality.
\begin{lemma}[Pointwise compensation]\label{lem:comp}
For every shallow point $p$ of height $z$ in \eqref{eq:reflect},
\begin{equation}\label{eq:compensation}
 C_p+E_p\ge 1-W(z)+0.10z .
\end{equation}
\end{lemma}
\begin{proof}
Write $h=h_p$, $s=1-R$, $D(z)=1-r(z)^2$ and $c_*=0.194076$.
By \eqref{eq:tau}, $5.4b>c_*$. For $z\le0.391$ we have
$1-W(z)=D(z)=4d(z)(1-d(z))\le2z^2$.

\subsection*{A volume estimate for intermediate heights}
The ball $B_s(h)$ can meet only the covering ball about $p$,
because $s+R=1$. Put $a=2z$. The two balls have a proper lens of
intersection when $0.23205\le z\le 0.355$, since $R-s<2z<R+s$. Its common circle lies in the plane at
signed distance $v=\frac{a^2+s^2-R^2}{2a}$ from $h$ towards $p$.
Adding the cap volumes of heights $s-v$ and $R-a+v$, using
$\pi q^2(r-\frac{q}{3})$ for a cap of height $q$ on a ball of radius
$r$, gives
\begin{equation}\label{eq:lens}
 E_p\ge V_0(z)=\rho\left[
 \frac{4\pi s^3}{3}-
 \frac{\pi(1-a)^2}{12a}\big(a^2+2a-3(s-R)^2\big)\right].
\end{equation}
The intersection volume decreases with $a$. For instance, on every
line parallel to the line of centers the overlap length of the two
intervals is nonincreasing.

\subsection*{Heights up to 0.355}
For $0<z\le0.2938$ put $x=\sqrt{1+2z}-1$. Then $0<x\le0.26$,
$z=x(1+\frac{x}{2})$ and \eqref{eq:ratio} gives
$C_p\ge \frac{c_*x}{0.52-x}$. Set
\[
 P(x)=(0.52-x)\left[2x\left(1+\frac{x}{2}\right)^2+0.10\left(1+\frac{x}{2}\right)\right].
\]
The shortfall $2z^2+0.10z-C_p$ is at most
$\frac{x(P(x)-c_*)}{0.52-x}$. The polynomial is increasing on this interval.
Indeed, for $a_x=1+\frac{x}{2}$ its derivative is
\[
 2(0.52-2x)a_x^2+2x(0.52-x)a_x-0.10(0.74+x).
\]
The first term exceeds $0.10$ for $x\le0.20$, and the second exceeds
$0.10$ for $0.20\le x\le0.26$. Since $P(0.21)<c_*$, contact alone
suffices up to $x=0.21$. The case $z=0$ is immediate.

For $0.21\le x\le0.23$ the positive part of the shortfall is less
than $0.004$ by evaluation at $0.23$, whereas
$V_0(0.23205)>0.004$. For $0.23\le x\le0.26$ the corresponding
bound at $0.26$ is less than $0.008$ and $V_0(0.25645)>0.008$.
These two arguments of $V_0$ are the heights at $x=0.21$ and $0.23$.
Monotonicity of $V_0$ proves the claim through $z=0.2938$.

For $0.2938\le z\le0.355$ we have $F(z)=0$ and $C_p\ge c_*$.
Differentiating \eqref{eq:lens} with $v$ as above yields
\[
 V_0'(z)=2\rho\pi(s^2-v^2)<0.77,\qquad
 D'(z)=4z\left(2-\frac{1}{d(z)}\right)>1 .
\]
It suffices to check the upper endpoint, where
$V_0(0.355)>0.087$ and $D(0.355)+0.10(0.355)-c_*<0.085$.

\subsection*{The first intersection of a ray for \texorpdfstring{$0.355\le z<\frac{1}{2}$}{heights from 0.355 up to 0.50}}
Here $2z>R$, so $h$ is outside $\U$. On a ray from $h$ let $t$ be
the distance to its first intersection with $\U$ (Figure~\ref{fig:ray}),
with $t=\infty$ if there is none. For $t<\frac{1}{2}$ we may count at least
\begin{equation}\label{eq:g}
 g(t)=\frac{\rho t^3}{3}+0.10553\,t^2
\end{equation}
per unit solid angle in \eqref{eq:Ep}. Indeed, the ray before the
first intersection contributes $\frac{\rho t^3}{3}$ by polar
integration. At its first intersection with a smooth exposed patch,
radial projection has area element
$\dd\Omega=\frac{|\cos\alpha|}{t^2}\dd S$, where $\alpha$ is the
angle with the surface normal. The visible area contributes at least
$\tau t^2$ per unit solid angle. First intersections on seams and
tangent rays form a null set of directions, since there are finitely
many balls. The use of the first intersection makes the projected
patches disjoint up to null sets.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.1cm,y=4.1cm,lab]
 \coordinate (h) at (0,0);
 \coordinate (v) at (1,0);
 \coordinate (a) at ($(v)+(172:.70710678)$);
 \fill[teal!8] (h) circle[radius=.5];
 \fill[navy!11] (v) circle[radius=.707107];
 \draw[navy!75,thick] (v) circle[radius=.707107];
 \draw[teal,dashed] (h) circle[radius=.5];
 \draw[gray!80,dotted] (h) circle[radius=.33];
 \draw[guide] (h)--(v);
 \draw[navy,arr] (h)--(a) node[pos=.56,above] {$t$};
 \draw[rust,thick] (a)--(v) node[pos=.59,above] {$R$};
 \draw[rust,very thick] (1,0) ++(166:.707107) arc (166:194:.707107);
 \node[point,label=left:{$h$}] at (h){};
 \node[point,label=right:{$v$}] at (v){};
 \node[point,fill=rust] at (a){};
 \draw[teal,arr] (-.54,.54) node[left] {$B_{\frac{1}{2}}(h)$}--(-.345,.361);
 \draw[gray!75!black,arr] (-.51,-.52) node[left] {$u$}--(-.23,-.235);
 \draw[rust,arr] (.48,.59) node[above] {visible patch}--(.31,.138);
 \node[navy] at (1,-.27) {$\olB_R(v)$};
\end{tikzpicture}
\caption{Section through an omitted center $h$ and a covering center
$v$ at distance one. A ray contributes volume up to its first hit
and a portion of the exposed surface there. The dotted circle has
radius $u=0.33$.}
\label{fig:ray}
\end{figure}

Fix $u=0.33$. When $t\ge\frac{1}{2}$ the volume term alone is
$\frac{\rho}{24}>g(u)$. For $u\le t<\frac{1}{2}$, monotonicity of $g$
gives the same lower bound $g(u)$. Starting from $4\pi g(u)$, it
therefore suffices to deduct the possible loss in directions with
$t<u$.

For a ball of radius $R$ whose center is at distance
$\sqrt{R^2+u^2}\le l\le R+u$ from $h$, these directions occupy at
most a fraction
\begin{equation}\label{eq:cap}
 F_u(l)=\frac{1}{2}\left(1-\frac{l^2+u^2-R^2}{2lu}\right)
\end{equation}
of the unit sphere. Indeed the angle available at radius $v\le u$
is largest at $v=u$, since the distance to tangency
$\sqrt{l^2-R^2}$ is at least $u$. Equivalently the cosine threshold
$\frac{l^2+v^2-R^2}{2lv}$ decreases up to that radius.
The fraction in \eqref{eq:cap} decreases with $l$.

\smallskip
\noindent\emph{Integrating the losses over radii.}
By the definition of $h$, all centers of $Y\setminus\{p\}$ have
distance at least one from $h$. In particular we may apply the
weighted kissing bound at $h$ to $(Y\setminus\{p\})\cup\{h\}$.
For $s\le v\le u$, write $F_v$ for \eqref{eq:cap} with $u$ replaced
by $v$ and set $F_v(l)=0$ for $l>R+v$. On $1\le l\le R+v$,
the cap formula applies since $R^2+u^2<1$. Moreover
\[
 -\partial_l F_v(l)=\frac{1+\frac{R^2-v^2}{l^2}}{4v}
 \ge\frac{1}{4u}>\frac{0.04}{0.26},\qquad
 F_v(1)\le F_u(1)<0.04.
\]
As $R+u<1.26$, comparison with the line through $F_v(1)$ of slope
$-\frac{F_v(1)}{0.26}$ gives $F_v(l)\le F_v(1)f(l)$ for all $l\ge1$.
Thus the fraction of directions hitting any of these balls by
radius $v$ is at most
\[
 \sum_{q\in Y\setminus\{p\}} F_v(|q-h|)
 \le12 F_v(1),\qquad
 F_v(1)=\frac{(v-s)(1+R-v)}{4v}.
\]
For a ray first hitting one of these balls at $t<u$, the deduction
is $g(u)-g(t)=\int_t^u g'(v)\dd v$. Integrate first over directions,
then over $v$. Even if the caps overlap, the deduction divided by
$4\pi$ is bounded by
\[
 12\int_s^u g'(v)F_v(1)\dd v
 \le 3R(\rho u+0.21106)(u-s)^2,
\]
using $g'(v)=v(\rho v+0.21106)$ and $1+R-v\le2R$.
Before deducting the effect of $p$ we may therefore use
\begin{equation}\label{eq:base}
 B_*=4\pi\big[g(u)-3R(\rho u+0.21106)(u-s)^2\big]>0.3324 .
\end{equation}

The center $p$ is at distance $2z$. For $z<0.391$ we discard the
entire contribution of the hemisphere facing $p$. For $z\ge0.391$,
$2z\ge0.782>\sqrt{R^2+u^2}$, so \eqref{eq:cap} applies. We obtain
\begin{equation}\label{eq:V1}
 E_p\ge V_1(z)=
 \begin{cases}
 B_*-2\pi g(u),&0.355\le z<0.391,\\[2pt]
 B_*-4\pi F_u(2z)\big(g(u)-g(2z-R)\big),
      &0.391\le z\le\frac{1}{2}.
 \end{cases}
\end{equation}
The value at $\frac{1}{2}$ is used only for comparison of endpoints.

\subsection*{Endpoint comparisons}
On the first branch $V_1(z)>0.1537$, whereas
$D(0.391)+0.10(0.391)-c_*<0.1382$. On the second branch both
nonnegative factors in the deduction are nonincreasing, so $V_1$
is nondecreasing. The requirement $J(z)=1-W(z)+0.10z-c_*$ is
also nondecreasing. Table~\ref{tab:gaps} compares the lower bound
at each left endpoint with the requirement at the right endpoint.

\begin{table}[htbp]
\centering
\caption{Integrated cap estimate. The available amount is rounded
down and the requirement up.}\label{tab:gaps}
\small
\begin{tabular}{@{}cccc@{}}
\toprule
Interval $[l,h']$ & $V_1(l)$, lower & $J(h')$, upper & Difference\\
\midrule
$[0.391,0.430]$ & 0.23291 & 0.20384 & 0.02907\\
$[0.430,0.460]$ & 0.27353 & 0.25400 & 0.01953\\
$[0.460,0.480]$ & 0.30239 & 0.28860 & 0.01379\\
$[0.480,0.490]$ & 0.31804 & 0.30622 & 0.01182\\
$[0.490,0.495]$ & 0.32414 & 0.31510 & 0.00904\\
$[0.495,0.500]$ & 0.32665 & 0.32403 & 0.00262\\
\bottomrule
\end{tabular}
\end{table}

\noindent Since every difference is positive and $C_p\ge c_*$ on
both branches, the proof is complete. No optimality of the penalty
$0.10z$ is asserted.
\end{proof}

\begin{corollary}[Planar windows]\label{cor:window}
Let $Q$ be as in Proposition~\ref{prop:planar}, and write
$P_Q=\{p\in P:y_p\in Q\}$. If a Borel set $J$ contains
$Q\times[-2,2]$, then
\begin{align}
 \#P_Q-\Delta_Y(J)
 &\le \sum_{p\in P_Q}\big(W(z_p)-0.10z_p\big)+O(\ell(Q)+1)
 \label{eq:window}\\
 &\le 2M|Q|+O(\ell(Q)+1).\notag
\end{align}
\end{corollary}
\begin{proof}
Apply Lemma~\ref{lem:allocation} to shallow sites at horizontal
distance at least three from the boundary of $Q$. All required
balls and points are in $J$, since $z_q<\frac{1}{2}+1.26$ for the
deep neighbors in that lemma. There are $O(\ell(Q)+1)$ remaining
shallow points by horizontal separation. Apply Lemma~\ref{lem:comp}
and then Proposition~\ref{prop:planar}.
\end{proof}
\section{From a plane to a convex boundary}\label{sec:global}
We continue to assume Proposition~\ref{prop:balance}. There are two
distinct uses of locality in this section. An interior cut transfers
the bound on the bulk count to the boundary. Averages over boundary
points then convert the planar estimate to a surface integral.

\subsection{The interior cut}
Let $D=tK$ and $X\subset D$ be unit separated. Apply the balance
proposition to $X$, using $\nu_i,c_i$ for its marked terms. Fix
$H>10r_0+10$ throughout. Set
\begin{equation}\label{eq:core}
 F=\{y\in D:\dist(y,\partial D)\ge H\},\qquad D_b=D\setminus F.
\end{equation}
Introduce the signed measure
\begin{equation}\label{eq:xi}
 \xi_t=(\mu_X-\rho\lambda)\res D_b+
             \sum_i\nu_i(F)\delta_{c_i}.
\end{equation}
Evaluating \eqref{eq:balance} on $F$ gives the exact relation
\begin{equation}\label{eq:bulk}
 \#X-\rho V(D)=\xi_t(\RR)-\Delta_X(F)\le\xi_t(\RR).
\end{equation}
A nonzero coefficient $\nu_i(F)$ requires a mark within $r_0$ of
$\partial F$. For $t$ large $F$ has nonempty interior, and points on
$\partial F$ have distance $H$ to $\partial D$. Thus $\xi_t$ is
supported at distance at most $H+r_0$ from $\partial D$, and its
total variation on any unit ball is uniformly bounded.

\subsection{The mean error of a supporting plane}
We quantify the flatness needed for reflection. Translate $K$ so
that $rB\subset K\subset r'B$, where $B$ is the closed unit ball.
In the estimates for general bodies in this section the constants
denoted by $O_K$ depend only on $r,r'$. In particular $S(K)=O_K(1)$
by the divergence theorem, since $x\cdot n(x)\ge r$ at regular
boundary points. The same observation gives a convenient comparison
between surface integration and integration over a shell.

\begin{lemma}[Mean deviation from the supporting plane]\label{lem:deviation}
For $1\le L\le t$ there is a nonnegative measurable error $e(x)$
on the regular part of $\partial K$, depending on $t,L$, with
\begin{equation}\label{eq:meanerror}
 \int_{\partial K} e(x)\dd S_x\le C_K \frac{L^2}{t} .
\end{equation}
With origin $tx$ and inward normal coordinate $z$ at $x$, one has
\begin{equation}\label{eq:sandwich}
 D\subset\{z\ge0\},\qquad
 \olB_{6L}(tx)\cap\{z\ge e(x)\}\subset D .
\end{equation}
\end{lemma}
\begin{proof}
Let $j$ be the gauge of $K$, so that $K=\{j\le1\}$. It is convex,
positively homogeneous and $\frac{1}{r}$-Lipschitz. At a regular boundary
point $\nabla j(x)=\frac{n(x)}{x\cdot n(x)}$, where $n$ is the outward
normal. This follows by identifying the supporting linear forms of
$j$ with the supporting planes of $K$ normalized to value one at
$x$. Such points have full surface measure \cite[Sec.~2.2]{Schneider}. Write
\[
 R_j(y,h)=j(y+h)-j(y)-\nabla j(y)\cdot h\ge0
\]
at differentiability points. We claim that for any fixed vector $h$,
\begin{equation}\label{eq:gauge}
 \int_{\partial K} R_j(x,h)\dd S_x\le C_K |h|^2 .
\end{equation}
Indeed, for $1\le a\le2$, homogeneity and convexity in the increment
give $R_j(ax,2h)=aR_j(x,\frac{2h}{a})\ge aR_j(x,h)$. The change of variables
$y=ax$ on the shell $2K\setminus K$ has volume element
$a^2(x\cdot n(x))\dd a\dd S_x$, by the area formula on boundary
charts \cite[Ch.~8]{Maggi}. Thus the left side of \eqref{eq:gauge} is bounded by a
constant times $\int\chi(y)R_j(y,2h)\dd y$, where $\chi$ is a
nonnegative smooth cutoff equal to one on $2r'B$ and supported
in $3r'B$. Translation and integration by parts give
\[
 \int_{\RR}\chi(y)R_j(y,2h)\dd y
 =\int_{\RR}j(y)\big[\chi(y-2h)-\chi(y)+2\nabla\chi(y)\cdot h\big]\dd y .
\]
For $|h|\le1$ Taylor's formula on a fixed bounded set gives the claim.
For $|h|>1$ it follows from the Lipschitz bound.

Take the eight corners $h_i$ of the cube $[-\frac{6L}{t},\frac{6L}{t}]^3$ in
fixed ambient coordinates and set $e(x)=r't\sum_i R_j(x,h_i)$.
Equation~\eqref{eq:gauge} gives \eqref{eq:meanerror}. Convexity in
the increment bounds $R_j(x,\frac{w}{t})$ by the sum over the corners
whenever $|w|\le6L$. Thus for $z=-w\cdot n(x)\ge e(x)$,
\[
 j(tx+w)=t-\frac{z}{x\cdot n(x)}+tR_j\left(x,\frac{w}{t}\right)\le t .
\]
This proves \eqref{eq:sandwich}.
\end{proof}

Call a regular point $x$ good if $e(x)\le\frac{1}{10}$. The complementary
set has area $O_K(\frac{L^2}{t})$ by \eqref{eq:meanerror}. At a good point
write $e=e(x)$ and take $L$ larger than a fixed constant depending
on $H,r_0$. In the box $|y|\le4L$, $|z|\le 3L$, with $y$ the
tangential coordinate, the boundary of $D$ is the graph of a
convex function with values in $[0,e]$. Indeed \eqref{eq:sandwich}
applies throughout a neighborhood of the box, and the vertical
sections of $D$ are intervals. On $|y|\le3L$ all subgradients
have norm at most $\frac{e}{L}$, by testing each direction a distance $L$
away. This controls all supporting normals there, even at singular
points. In the smaller box $|y|\le 2L$, $|z|\le 2L$ the core $F$
is bounded below by a graph of height in $[H,H+e]$, by testing
the inclusion of a closed ball of radius $H$ in $D$.

\subsection{Matching the two cuts}
Work at a good point in these coordinates.
Let $Q$ be the disk of radius $L$ centered at zero in the supporting
plane. In these coordinates form $Y=X\cup TG$ as in \eqref{eq:reflect}
and define
\[
 h_0=H+3r_0+3,\qquad Z=Q\times[-h_0,h_0],\qquad
 J=Z\setminus(F\cup TF),\qquad D_Q=D_b\cap Z .
\]
The two end caps of $Z$ lie inside the respective cores at distance
greater than $2r_0$ from their boundaries.
We keep the exact cuts $\partial F$ and $T\partial F$ even when they
carry point masses (Figure~\ref{fig:cuts}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,lab]
 \fill[navy!7] (-4.4,1.1)--(-1.2,1.04)--(0,1.02)--(1.2,1.04)--(4.4,1.1)--(4.4,1.89)--(-4.4,1.89)--cycle;
 \fill[navy!7] (-4.4,-1.1)--(-1.2,-1.04)--(0,-1.02)--(1.2,-1.04)--(4.4,-1.1)--(4.4,-1.89)--(-4.4,-1.89)--cycle;
 \fill[teal!6] (-4.4,1.1)--(0,1.02)--(4.4,1.1)--(4.4,-1.1)--(0,-1.02)--(-4.4,-1.1)--cycle;
 \draw[guide] (-4.4,0)--(4.4,0) node[right,black] {$z=0$};
 \foreach \s in {-1,1}{
  \begin{scope}[yscale=\s]
   \draw[edge] (-4.4,1.1)..controls(-1.45,.99)and(1.45,.99)..(4.4,1.1);
   \draw[teal,densely dashed] (-4.4,.19)..controls(-1.45,-.063)and(1.45,-.063)..(4.4,.19);
   \draw[rust,fill=rust!10,fill opacity=.65] (-2.02,1.04) circle[radius=.38];
   \fill[rust] (-2.02,1.04) circle[radius=1.5pt];
   \draw[guide] (-2.02,0)--(-2.02,.65);
  \end{scope}
 }
 \draw[navy] (-4.4,-1.89) rectangle (4.4,1.89);
 \node at (0,1.49) {$F$};
 \node at (0,-1.49) {$TF$};
 \node at (0,.54) {$J$};
 \node[rust,anchor=east] at (-2.48,1.46) {$\nu_i$};
 \node[rust,anchor=east] at (-2.48,-1.46) {$T_\#\nu_i$};
 \node[below right] at (4.4,1.27) {$\partial F$};
 \node[above right] at (4.4,-1.27) {$T\partial F$};
 \draw[teal,arr] (3.15,.54) node[above] {$\partial D$}--(2.83,.1);
 \draw[teal,arr] (3.15,-.54) node[below] {$T\partial D$}--(2.83,-.1);
 \draw[<->,navy] (-4.4,-2.09)--(4.4,-2.09) node[midway,below] {$2L$};
\end{tikzpicture}
\caption{A vertical section of the cylinder $Z$. The two supporting
balls of marked terms cross the actual cuts. Each contributes
$-\nu_i(F)$ on $J$. The dashed curves indicate the outer boundaries.
The vertical deviations have been exaggerated.}
\label{fig:cuts}
\end{figure}

Put $H_Q=\sum_{c_i\in Z}\nu_i(F)$. We claim
\begin{equation}\label{eq:match}
 \#(Y\cap J)-\rho V(J)+\Delta_Y(J)
       =-2H_Q+O_H(L+1).
\end{equation}
Indeed, apply \eqref{eq:balance} to $Y$ on $J$. Ignore temporarily
the terms whose marks lie within horizontal distance $2r_0$ of the
side wall and within $r_0$ of the vertical range of $Z$. Their number
is $O_H(L+1)$ by the local bound on marks. A remaining term can
contribute only if its supporting ball crosses a cut. Near the upper
cut the full neighborhood determining the term lies in $z>\frac{1}{2}$,
where $Y$ agrees with $X$. On that ball the indicator of $J$ is
$1-\ind_F$. Its contribution is therefore $-\nu_i(F)$ by zero
total mass. Near the lower cut the corresponding neighborhood is in
$z<-\frac{1}{2}$, where $Y$ agrees with $TX$. Its contribution is
$(T_\#\nu_i)(J)=-\nu_i(F)$, with $T_\#$ denoting pushforward.
Every mark contributing to $H_Q$ off the side strip has both
counterparts. This proves \eqref{eq:match}, with the same side estimate
for omitted marks of $X$.

All shallow points over $Q$ belong to $D_Q$. Since the
cores include their boundaries, membership is preserved under
reflection at both cuts, even for centers lying on a cut. Hence
\begin{equation}\label{eq:two}
 \#(Y\cap J)=2\#(X\cap D_Q)-\#P_Q,\qquad
 V(J)=2V(D_Q)+O(eL^2).
\end{equation}
The volume error is the gap between the two outer graphs over $Q$.
Its thickness is at most $2e$. We also have $Q\times[-2,2]\subset J$.

Combining \eqref{eq:match}, \eqref{eq:two}, and
Corollary~\ref{cor:window} now gives
\begin{align}
 \xi_t(Z)
 &=\frac{\#P_Q-\Delta_Y(J)}{2}
       +O_H(L+eL^2)\label{eq:cylinder}\\
 &\le\frac{1}{2}\sum_{p\in P_Q}\big(W(z_p)-0.10z_p\big)
       +O_H(L+eL^2)\label{eq:weightedcyl}\\
 &\le M\pi L^2+O_H(L+eL^2).\label{eq:unweightedcyl}
\end{align}
This is where the factor $\frac{1}{2}$ multiplying the planar density
enters the proof.

\subsection{Quantitative averaging for signed measures}
Replacing a signed measure by its total variation in the main term
would lose cancellation. We use total variation only in estimating
the errors.

\begin{lemma}[Boundary averaging]\label{lem:average}
Let $\sigma_t$ be a finite signed measure supported within a fixed
distance $B_0$ of $\partial D$ with $|\sigma_t|(B_1(y))\le C$ for
all $y$. Take $L_0\le L\le c_Kt$, where $L_0$ is sufficiently large
relative to $B_0,H,r_0$ and $0<c_K\le1$ sufficiently small. Suppose
that at almost every good point
\begin{equation}\label{eq:localhyp}
 \sigma_t(B_L(tx))\le a(x)\pi L^2+C'(L+e(x)L^2)
\end{equation}
for a bounded measurable $a$ on $\partial K$. Then
\begin{equation}\label{eq:avgbound}
 \sigma_t(\RR)\le t^2\int_{\partial K}a(x)\dd S_x
                +O_K\left(\frac{t^2}{L}+tL^2\right).
\end{equation}
The constant also depends on $B_0,C,C'$ and $\|a\|_\infty$.
\end{lemma}
\begin{proof}
Set $A_L(y)=\HH(\partial D\cap B_L(y))$. On the support of $\sigma_t$
one has $A_L(y)\ge c L^2$ with $c>0$ depending only on $r,r'$.
Also $|\sigma_t|(B_L(tx))=O_K(L^2)$ uniformly for $x\in\partial K$.
In fact $u\mapsto \frac{u}{j(u)}$ is a bi-Lipschitz parametrization from
$\Sph$ onto $\partial K$ with both constants controlled by $r,r'$,
since $\frac{1}{r'}\le j(u)\le\frac{1}{r}$ and the inverse is normalization.
Thus a surface patch centered on $\partial D$ of radius $l\le 3c_Kt$
has area comparable to $l^2$. For the lower bound use a closest
boundary point to $y$ and radius $L-B_0$. For the variation bound,
cover the boundary in the enlarged window by $O_K(L^2)$ unit balls
using a maximal separated family and the area comparison. Enlarge
these balls by $B_0$ and use the local variation bound.

By Fubini and the change of scale on $\partial K$,
\begin{equation}\label{eq:fubini}
 \frac{\sigma_t(\RR)}{t^2}
 =\int_{\partial K}\left(\int_{B_L(tx)}
       \frac{1}{A_L(y)}\dd\sigma_t(y)\right)\dd S_x .
\end{equation}
Indeed, the surface measure of the $x$ contributing at a given
$y$ is $\frac{A_L(y)}{t^2}$. The inner integral is uniformly bounded.
At a good $x$, for $y\in B_L(tx)$ in the support of $\sigma_t$,
the normal coordinate of $y$ has absolute value at most $B_0+e$.
The projection of the graph inside $B_L(y)$ contains a disk of
squared radius $L^2-(B_0+2e)^2$ and is contained in a disk of
radius $L$, both centered at the projection of $y$. Its area
factor is between one and $\sqrt{1+\left(\frac{e}{L}\right)^2}$. It follows that
$A_L(y)=\pi L^2+O_{B_0}(1)$. The inner integral at $x$ is therefore
\[
 \frac{\sigma_t(B_L(tx))}{\pi L^2}+O_K(L^{-2})
 \le a(x)+O_K(L^{-1}+e(x)).
\]
Integrating this estimate, using the uniform bound on the exceptional
set and \eqref{eq:meanerror}, proves \eqref{eq:avgbound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} given Proposition~\ref{prop:balance}]
At a good point take $L>2h_0$. On the support of $\xi_t$ in either
$Z$ or $B_L(tx)$ we have $|z|\le H+r_0+1$. Consequently the symmetric
difference of these windows on that support lies in a cylindrical
rim of bounded width and bounded height, coverable by $O_H(L)$
unit balls. We may therefore use \eqref{eq:unweightedcyl} in
Lemma~\ref{lem:average} for $\sigma_t=\xi_t$, with $a=M$.
Equations \eqref{eq:bulk} and \eqref{eq:avgbound} give
\begin{equation}\label{eq:twoscales}
 \#X-\rho V(D)+\Delta_X(F)
 \le MS(D)+O_K\left(\frac{t^2}{L}+tL^2\right).
\end{equation}
For large $t$, $L=t^{\frac{1}{3}}$ balances the two errors. Since the core
loss is nonnegative this proves \eqref{eq:main}. Bounded $t\ge1$
are covered by enlarging the constant, using disjoint radius-$\frac{1}{2}$
balls about the centers. All bounds used so far are uniform for
the stated inner and outer radii.

For a fixed polytope, trim a strip of constant width along the edges
of each scaled facet. Choose the width large enough that throughout
the normal prism of half-height $h_0$ over the trimmed facet, and
in the additional fixed neighborhoods used for the cuts, all other
facet constraints are inactive at the relevant depths. Indeed, the
slack of each other unit-normal inequality restricted to the facet
is affine. For nonzero tangential gradient its value at in-plane
distance $w$ from the boundary is at least $w$ times the norm
of this gradient, by comparison on the in-plane disk of radius $w$.
Parallel distinct facets have separation growing linearly in $t$.
We may thus require all other slacks to exceed $3h_0$ throughout
each prism, and the prisms are disjoint. On each such prism the
two cuts are planar. Equations \eqref{eq:cylinder}--\eqref{eq:unweightedcyl}
apply with the trimmed polygon $Q$, no graph error, side error
$O_H(\ell(Q)+1)$ and $\pi L^2$ replaced by $|Q|$.
The remaining support of $\xi_t$ lies within a fixed distance of
the edges and vertices, since a nearest boundary point in a
trimmed facet would put the mark in its prism. This region is
covered by $O_K(t)$ unit balls. Summation and \eqref{eq:bulk}
give \eqref{eq:poly}, again with the additional term $\Delta_X(F)$
on the left for each $X$.
\end{proof}

\section{Quantitative boundary stability}\label{sec:harm}
Let $D=tK$ and let $X\subset D$ be unit separated. For $p\in X$
put $d_p=\dist(p,\partial D)$ and $P^*=\{p:d_p<\frac{1}{2}\}$. At a nearest
boundary point choose any outward supporting unit normal $n_p$.
Write $n$ for the outer normal at regular points and
$\mathcal S_D=n_\#(\HH\res\partial D)$ for the surface area measure
on $\Sph$ \cite[Sec.~4.2]{Schneider}. Define
\[
 \zeta_X=\frac{1}{2}\sum_{p\in P^*} W(d_p)\delta_{n_p},\qquad
 Q_X=\zeta_X(\Sph),\qquad
 \widehat\zeta_X=\frac{1}{2}\sum_{p\in P^*}\delta_{n_p}.
\]
The heights $d_p$ refer to the actual boundary. The heights $z_p$
in \eqref{eq:weightedcyl} refer to a single supporting plane.

For a signed measure $\omega$ on $\Sph$ let
$\|\omega\|_{\rm BL}^*$ be the supremum of
$|\int\psi\dd\omega|$ over $\|\psi\|_\infty\le1$ and
$\operatorname{Lip}(\psi)\le1$, using Euclidean distance on $\Sph$.
The error scale and norm will depend on the class of bodies.
\[
 \renewcommand{\arraystretch}{1.5}\begin{array}{c|cc}
 &\mathcal R_K(t)&\|\omega\|_*\\ \hline
 \text{general convex body}&t^{\frac{5}{3}}&\|\omega\|_{\rm BL}^*\\
 \text{fixed polytope}&t&|\omega|(\Sph).
 \end{array}
\]
In the second line the norm is total variation. All constants below
are uniform over the admissible point sets and choices of normals.

\begin{proposition}[Depth and normal discrepancy]\label{prop:dir}
With $F$ as in \eqref{eq:core}, one has
\begin{align}
 \#X-\rho V(D)+\Delta_X(F)+\frac{1}{20}\sum_{p\in P^*}d_p
   &\le Q_X+O_K(\mathcal R_K(t)),\label{eq:depth}\\
 \int_{\Sph}\varphi\dd\zeta_X
   &\le M\int_{\Sph}\varphi\dd\mathcal S_D
       +O_{K,A}(\mathcal R_K(t)).\label{eq:normal}
\end{align}
Here $0\le\varphi\le A$ and $\operatorname{Lip}(\varphi)\le A$
for any fixed $A$. For a fixed polytope \eqref{eq:normal} holds
for all Borel $0\le\varphi\le A$. In particular,
\begin{equation}\label{eq:strength}
 \#X+\Delta_X(F)+\frac{1}{20}\sum_{p\in P^*}d_p+
 \|\zeta_X-M\mathcal S_D\|_*
 \le \rho V(D)+MS(D)+O_K(\mathcal R_K(t)).
\end{equation}
\end{proposition}
\begin{proof}
At a supporting plane $0\le d_p\le z_p$. The function
$W(z)-0.10z$ is positive and nonincreasing on $[0,\frac{1}{2}]$. Thus in
\eqref{eq:weightedcyl} we may replace $z_p$ by $d_p$ and enlarge
$P_Q$ to $P^*\cap Z$. Apply Lemma~\ref{lem:average} with $a=0$ to
\[
 \sigma_t=\xi_t-\frac{1}{2}\sum_{p\in P^*}
                \big(W(d_p)-0.10d_p\big)\delta_p .
\]
The rim estimate used for \eqref{eq:twoscales} holds also for this
measure by separation. With $L=t^{\frac{1}{3}}$, \eqref{eq:bulk} proves
\eqref{eq:depth} for a general convex body.

For \eqref{eq:normal} use the positive spatial measure
$\sigma_t=\frac{1}{2}\sum_{p\in P^*}W(d_p)\varphi(n_p)\delta_p$.
In $B_L(tx)$ at a good point we have
\[
 0\le z_p-d_p\le e,\qquad |n_p-n(x)|\le \frac{2e}{L}
\]
by \eqref{eq:sandwich} and the subgradient bound. Indeed, any chosen
nearest point is within $L+\frac{1}{2}$ of $tx$ and has height in $[0,e]$.
In particular $0\le z_p\le\frac{1}{2}+e$. Replace the coordinates of these
centers by
\[
 \widetilde y_p=(1+2e)y_p,\qquad
 \widetilde z_p=\min\left\{z_p,\frac{1}{2}\right\}.
\]
The new points are unit separated. Each original squared horizontal
distance is at least $1-(\frac{1}{2}+e)^2\ge0.64$. Clipping decreases a
vertical difference in absolute value by at most $e$, so its square
loses at most $1.2e$. The gain in the horizontal square is at least
$4e(0.64)$. This explicit adjustment permits the use of
Proposition~\ref{prop:planar} even at the height cutoff.

There are $O(L^2)$ such centers by horizontal separation, and
$|\widetilde z_p-d_p|\le e$. Since $W$ is Lipschitz, applying
\eqref{eq:projection} in the disk of radius $(1+2e)L$ gives
\[
 \sigma_t(B_L(tx))
 \le M\varphi(n(x))\pi L^2+O_A(L+eL^2).
\]
Lemma~\ref{lem:average} with $L=t^{\frac{1}{3}}$ gives \eqref{eq:normal}.

For a polytope sum over the trimmed prisms used for \eqref{eq:poly}.
In each prism all shallow sites have $d_p=z_p$ and the same facet
normal. Equation~\eqref{eq:weightedcyl} yields the first estimate and
Proposition~\ref{prop:planar} the second, multiplying the latter
by the value of $\varphi$ on the facet normal. The edge neighborhoods
account for $O_K(t)$ sites and $O_K(t)$ total variation of $\xi_t$.
Thus the estimates hold at the linear scale, with no continuity
condition on the test.

Finally use $\varphi=1\pm\psi$ in \eqref{eq:normal} for the indicated
unit test class. Uniformly in $\psi$ this gives
\[
 Q_X+\left|\int_{\Sph}\psi\dd(\zeta_X-M\mathcal S_D)\right|
 \le MS(D)+O_K(\mathcal R_K(t)).
\]
Taking the supremum and using \eqref{eq:depth} proves
\eqref{eq:strength}.
\end{proof}

The same argument applies to each fixed uniformly bounded Lipschitz
family with supremum norm at most one, with a constant depending on
its common Lipschitz bound. For example, let
$P_5(u)=\frac{63u^5-70u^3+15u}{8}$. The tests $P_5(a\cdot n)$,
$a\in\Sph$, are uniformly Lipschitz and bounded by one in modulus.
Writing $T_X(a)=\int P_5(a\cdot n)\dd\zeta_X$ and
$\Phi_D(a)=\int P_5(a\cdot n)\dd\mathcal S_D$, we obtain
\begin{equation}\label{eq:strong}
 \#X+\Delta_X(F)+\frac{1}{20}\sum_{p\in P^*}d_p+
 \norm{T_X-M\Phi_D}_{\infty}
 \le \rho V(D)+MS(D)+O_K(\mathcal R_K(t)).
\end{equation}

\begin{corollary}[Near equality and facet counts]\label{cor:equality}
Define $E_X=(\rho V(D)+MS(D)-\#X)_++\mathcal R_K(t)$. Then
\begin{equation}\label{eq:unweighted}
 \Delta_X(F)+\sum_{p\in P^*}d_p+
 \|\widehat\zeta_X-M\mathcal S_D\|_*=O_K(E_X).
\end{equation}
In particular for $0<\alpha<\frac{1}{2}$ the number of shallow centers
at depth at least $\alpha$ is $O_K(\frac{E_X}{\alpha})$.
For a fixed polytope and any facet $G$ of $K$ with normal $n_G$,
\begin{equation}\label{eq:facets}
 \#\{p\in P^*:n_p=n_G\}
   =2M t^2\HH(G)+O_K(E_X).
\end{equation}
If $\#X-\rho V(D)=MS(D)+o(t^2)$ along a sequence, then
$\sum_{p\in P^*}d_p=o(t^2)$ and for every continuous $\psi$ on $\Sph$,
\[
 \lim_{t\to\infty}\frac{1}{t^2}\sum_{p\in P^*}\psi(n_p)
 =2M\int_{\partial K}\psi(n)\dd S .
\]
\end{corollary}
\begin{proof}
Since $0\le1-W(z)\le 2z^2+0.004\eta(z)\le1.02z$, the total
variation of $\widehat\zeta_X-\zeta_X$ is at most
$0.51\sum_{p\in P^*}d_p$. Apply \eqref{eq:strength} and the triangle
inequality. Counting depths gives the tail bound. The indicator of
$\{n_G\}$ is admissible for the polytope estimate. For the last
claim use $\mathcal S_D=t^2\mathcal S_K$ and approximate continuous
tests uniformly by Lipschitz functions. Total masses after division
by $t^2$ are bounded by the constant test.
\end{proof}

For the regular tetrahedron of Example~\ref{ex:sharp}, at every
positive integer $m$ the same example gives $E_X=m$ for any
maximizing set in $mK$. In particular each of its four facet
normals carries $\frac{m^2}{2}+O(m)$ shallow centers, and their total
depth over all normals is $O(m)$. These statements concern every
maximizer, without assuming it has the lattice arrangement of the
example.

\subsection{Where the shallow centers lie}
The normal measure does not distinguish two parts of the same
facet. We can also locate the shallow centers along the boundary.
For each $p\in P^*$ write $t u_p$ for the chosen nearest point,
so $u_p\in\partial K$ and $n_p$ is a supporting normal there.

\begin{corollary}[Positions and normals]\label{cor:positions}
For every $\Psi:\partial K\times\Sph\to[-1,1]$ of Lipschitz
constant at most one in each variable,
\begin{equation}\label{eq:joint}
 \left|\sum_{p\in P^*}\Psi(u_p,n_p)
 -2M t^2\int_{\partial K}\Psi(x,n(x))\dd S_x\right|
 \le C_K E_X .
\end{equation}
For a fixed polytope, Borel dependence on the normal suffices,
with the same Lipschitz bound in position. Moreover for every
facet $G$ and every convex Borel subset $A\subset G$,
\begin{equation}\label{eq:patch}
 \left|\#\{p\in P^*:u_p\in A\}-2M t^2\HH(A)\right|
 \le C_K E_X .
\end{equation}
The constants are independent of the test, the choices at ties and
the set $A$, which may vary with $t$.
\end{corollary}
\begin{proof}
First replace $\varphi(n_p)$ by $\varphi(u_p,n_p)$ in the proof
of \eqref{eq:normal}, with a test valued in $[0,1]$ satisfying
the indicated regularity. In a good window,
$|u_p-x|\le\frac{L+\frac{1}{2}}{t}$. Freezing the position variable at $x$
therefore adds $O(\frac{L^3}{t})$ to the window error. In
\eqref{eq:fubini} this gives a total error $O(tL)$, absorbed by
\eqref{eq:avgbound}. The resulting estimate is
\begin{equation}\label{eq:positionupper}
 \frac{1}{2}\sum_{p\in P^*} W(d_p)\varphi(u_p,n_p)
 \le M t^2\int_{\partial K}\varphi(x,n(x))\dd S_x
      +O_K(\mathcal R_K(t)).
\end{equation}

For the polytope rate use the trimmed prisms instead. On a trimmed
facet $Q\subset tG$ the nearest boundary point is the perpendicular
projection $y$ and the normal is $n_G$. Apply
Corollary~\ref{cor:spatial} with $g(y)=\varphi(\frac{y}{t},n_G)$.
Here $b_Q=O_K(t)$, $|Q|=O_K(t^2)$ and the Lipschitz constant is at
most $\frac{1}{t}$. The discarded strips and edge neighborhoods contribute
$O_K(t)$ as before. This proves \eqref{eq:positionupper} at the
linear scale. It also proves that estimate for both
$\varphi(x,n)=\ind_A(x)$ and $1-\ind_A(x)$. Indeed we can use
constant weight one separately on $Q\cap tA$ and $Q\setminus tA$.
Their boundaries lie on the two boundaries of $Q$ and $tA$ in
the facet plane. A planar convex set of diameter $O_K(t)$ has
perimeter $O_K(t)$ by monotonicity of convex perimeter, and a
segment or point is covered by a single curve of that length or
less. On the other trimmed facets the indicators are constant.

Finally, \eqref{eq:depth} gives $Q_X\ge MS(D)-O_K(E_X)$.
Use \eqref{eq:positionupper} for $\frac{1\pm\Psi}{2}$ and this lower
bound for the total mass. Removing $W$ costs $O_K(E_X)$ by the
proof of Corollary~\ref{cor:equality}. This proves \eqref{eq:joint}.
The same argument with the two complementary indicators proves
\eqref{eq:patch}.
\end{proof}

In particular, on any facet $G$ of the unit regular tetrahedron,
every maximizing set in $mK$ satisfies, uniformly over convex
Borel sets $A\subset G$ of positive area,
\[
 \frac{\#\{p\in P^*:u_p\in A\}}{m^2\HH(A)}
 =\frac{2}{\sqrt3}+O\!\left(\frac{1}{m\HH(A)}\right).
\]
Thus the projected number density tends to the optimal planar
density even on shrinking convex patches provided
$m\HH(A)\to\infty$. This concerns centers of depth less than
$\frac{1}{2}$ and does not require them to be on the facet.

\section{The finite decomposition and the inputs from Hales}\label{sec:cells}
We now turn to the proof of Proposition~\ref{prop:balance}. The
construction below uses the actual finite set, including all gaps in
its union of balls. Saturated extensions will only be used to establish
inequalities about individual cells and clusters of cells.
For the underlying partition of space see Marchal \cite{Marchal}.

\subsection{Conventions and normalization}\label{sec:normalize}
A packing is saturated if no further center can be inserted at
distance at least one from all existing centers. For a cell $C$ let
$V_C$ consist only of its packing centers. Let $\Omega_{Cv}$ be the
solid angle in steradians at $v\in V_C$, and $\theta_{Ce}$ the
interior dihedral angle along an unordered pair $e$ of distinct
members of $V_C$. Set
\begin{equation}\label{eq:gamma}
 \gamma_C=\rho V(C)
 -\frac{A_0}{4\pi}\sum_{v\in V_C}\Omega_{Cv}
 +\frac{b}{\pi}\sum_{e\in\binom{V_C}{2}}\theta_{Ce}f(|e|).
\end{equation}
The notation $|e|$ means the distance between its endpoints.

We use the following inputs in the normalization of
\cite[Defs.~6.70, 6.79, 6.88--6.91]{Hales}. Hales takes minimum
center distance two. Halving lengths makes his edge parameter,
the original half-length, equal to our $|e|$. The original cutoff
$\sqrt2$ becomes $R$. To express his cell score in units of
center count, multiply the original score by $\frac{\rho}{8}$.
His constants $m_1,m_2$ satisfy
\[
 m_1-12m_2=\frac{1}{\sqrt2},\qquad
 \rho m_1=A_0,\quad \rho m_2=b .
\]
In particular the coefficients of total solid angle and weighted
dihedral angle in \cite[Eq.~(6.80)]{Hales} become
$-\frac{A_0}{4\pi}$ and $\frac{b}{\pi}$, respectively. This gives
\eqref{eq:gamma} with no further scaling of the angles.

An edge is \emph{critical} if $h_-\le |e|\le h_+$, where
$h_+=1.3254$ and $h_-$ is exactly the root specified in
\cite[Def.~6.88]{Hales} in the interval $[1.231,1.232]$.
Write $k_C$ for the number of critical edges of $C$. To fix the
signs, put
\[
 \beta_0(l)=0.005\left(1-\frac{(l-1.26)^2}{(h_+-1.26)^2}\right).
\]
If a four-center cell has exactly two critical edges $e,e'$ and
these are opposite, set
\[
 \beta_{eC}=\frac{\rho}{8}\big(\beta_0(|e|)-\beta_0(|e'|)\big).
\]
In all other cases put $\beta_{eC}=0$. Thus
$\sum_{e\text{ critical in }C}\beta_{eC}=0$ for every $C$.

\begin{lemma}[Saturated cell inequalities, Hales]\label{lem:external}
For the Marchal cells of a saturated packing, the following hold.
\begin{align}
 k_C=0&\quad\Longrightarrow\quad\gamma_C\ge0,
       \label{eq:noncrit}\\
 \Gamma_e&=\sum_{C:\,e\in\binom{V_C}{2}}
          \left(\frac{\gamma_C}{k_C}+\beta_{eC}\right)\ge0
             \quad\text{for each critical }e.\label{eq:cluster}
\end{align}
\end{lemma}
These are Lemma~6.92 and Theorem~6.93 of \cite{Hales}. Their
computer-assisted proofs are external inputs. In \eqref{eq:cluster}
the summation requires the entire cluster incident to $e$.
In particular we do not assume that $\gamma_C$ has a sign when
$k_C>0$.

\subsection{Constructing the cells directly for a finite set}
Given a finite unit-separated set $Y$, divide $\U_Y$ into the truncated
Voronoi regions
\[
 K_v=\{y: |y-v|\le R,\ |y-v|\le |y-u|\text{ for all }u\in Y\}.
\]
Each $K_v$ is convex and contains $v$ in its interior. Cone from
$v$ to the spherical and planar parts of $\partial K_v$. All
decompositions by volume below disregard sets of three-dimensional
measure zero.

\smallskip
\noindent\emph{One center.}
The spherical parts are the exposed patches of $\partial\U_Y$, up
to sets of area zero where spheres intersect. Combine the cones
over all patches belonging to the same $v$ into one cell. If the
patches have total area $a_v$, this cell has volume
$\frac{R a_v}{3}$ and solid angle $\frac{a_v}{R^2}$ at $v$.
It has no edge, and by \eqref{eq:tau} its score is exactly
\begin{equation}\label{eq:one}
 \gamma_C=\tau a_v .
\end{equation}
No comparison with a saturated packing is needed for these cells.

\smallskip
\noindent\emph{The disk of an edge.}
For $e=\{v,w\}$ of length $2a<2R$ use midpoint $o$ and the
perpendicular bisector plane $L_e$. Set $m=\sqrt{R^2-a^2}$ and
\begin{align}
 D_e&=\{y\in L_e:|y-o|\le m\},\notag\\
 F_e&=\{y\in D_e:|y-u|\ge |y-v|
                  \text{ for all }u\in Y\setminus\{v,w\}\}.
 \label{eq:face}
\end{align}
The common face $F_e=K_v\cap K_w$ is a disk intersected with
half-planes. For any other center $u$,
$|u-o|^2\ge1-a^2>a^2$. Thus $o$ is strictly interior relative to
$L_e$. Pairs of distance at least $2R$ contribute no positive-area
face. Subdivide $F_e$ by joining $o$ to its boundary. Cone this
subdivision to $v$ and to $w$.

\smallskip
\noindent\emph{Two centers.}
Each circular arc gives a sector of a double cone. For any arc
length, its volume, both endpoint solid angles and the dihedral
angle along $e$ are proportional to its angular width at $o$. For
a long arc these quantities are defined additively on subarcs. In
fact a sector of width $\theta$ has volume $\frac{a m^2\theta}{3}$
and solid angle $\theta(1-\frac{a}{R})$ at each endpoint, by integration
in polar angle up to $\arccos\frac{a}{R}$. A complete circle gives
dihedral angle $2\pi$.

\smallskip
\noindent\emph{Three centers.}
A positive-length straight side corresponds to equality with a
third center $u$. The circumradius $r$ of $vwu$ is less than $R$
since the side meets the disk interior. All three side lengths are
less than $\sqrt2$ and at least one, so the triangle is acute. Its
circumcenter $c$ belongs to the relative interior of the side.
In fact, writing $c=\sum_{i=1}^3 t_i v_i$ as a strict convex
combination of the three centers, we find for any other center $q$
\[
 |q-c|^2=\sum_{i=1}^3t_i|q-v_i|^2-r^2\ge1-r^2>r^2 .
\]
Thus no other inequality is tight at $c$. Split the side at $c$.
For an endpoint $y$ on the circle $\partial D_e$, the corresponding
piece has vertices $v,o,c,y$ in $K_v$ and $w,o,c,y$ in $K_w$.
Taking all three edges of the triangle gives six pieces. Their
bases triangulate $vwu$ by its edge midpoints and $c$, so their
union is precisely $\conv\{v,w,u,y\}$. Its packing centers are
$v,w,u$.

\smallskip
\noindent\emph{Four centers.}
If the endpoint $y$ is in the disk interior, it is a Voronoi
vertex equidistant from at least four centers at a radius $r<R$.
The vectors from $y$ to those centers have pairwise strictly negative
inner products, since $r^2-\frac{1}{2}<0$. A linear dependence cannot
have coefficients of both signs. Otherwise taking the inner product
of its positive and negative sums would make a squared norm negative.
A one-sign dependence has no zero coefficient, by taking the inner
product with any omitted vector. It follows that the space of
dependences has dimension at most one. Thus there are exactly four
centers and $y$ lies strictly inside their tetrahedron. In each
triangular face the six subtriangles just described partition the
face. Coning all four partitions to $y$ gives the 24 pieces of the
tetrahedron, counted together as one cell.

This construction partitions $\U_Y$ and agrees on every shared
face. In particular the center angles sum to $4\pi$ at each
center. The angles around $e$ sum to $2\pi$ because their planar
sectors fill a neighborhood of $o$ in $F_e$. The use of all pairs
of centers as edges is consistent with this construction. Each
triangle or tetrahedron above has all its center pairs of length
less than $2R$.

\section{Protecting one truncated face during saturation}\label{sec:transfer}
The following lemma addresses the use of \eqref{eq:cluster} for the
finite decomposition. A completion of the whole original packing
might alter the cluster. We are free to discard a constraint that
cannot cut the disk of the particular edge.

\begin{lemma}[Saturation preserving a marked face]\label{lem:protect}
For each edge $e$ with $1\le |e|<2R$ of a finite unit-separated set
there is a saturated packing containing the two endpoints with the
same $F_e$ and the same center labels on its positive-length straight
sides. It preserves every original single constraint that removes
positive area from $D_e$.
\end{lemma}
\begin{proof}
Use axial and transverse coordinates $(x,y)\in\R\times\R^2$ with
$o=0$, $v=(-a,0)$, $w=(a,0)$ and $r=|y|$. Put
\begin{equation}\label{eq:active}
 \A=\{(x,y): x^2+(|y|-m)^2<R^2\}.
\end{equation}
The minimum of $|p-(0,z)|^2-|v-(0,z)|^2$ over $|z|\le m$ for
$p=(x,y)$ equals
\[
 x^2+r^2-a^2-2rm=x^2+(r-m)^2-R^2.
\]
Thus membership in $\A$ is exactly the condition that the constraint
of $p$ alone cuts off positive area from $D_e$. A center on
$\partial\A$ can impose equality only at a point of the circle. Indeed
$r>0$ for an admissible center there, as seen below.

For a point in $\overline{\A}$ at unit distance or more from both
endpoints, one has
\begin{equation}\label{eq:radial}
 |x|\le m,\qquad 1-(a-|x|)^2\le r^2,\qquad
 r\le m+\sqrt{R^2-x^2}.
\end{equation}
The last two inequalities follow from the endpoint constraints and
the closure of \eqref{eq:active}. Substitute the upper bound for $r$ into
$(a-|x|)^2+r^2\ge1$. Using $a^2+m^2=R^2=\frac{1}{2}$ gives
$a|x|\le m\sqrt{R^2-x^2}$. Squaring gives the first inequality.
In particular $|x|\le m\le\frac{1}{2}\le a$ and $r>0$.

Keep the endpoints and the original centers in $\A$. Discard the
other centers for this construction. Add a maximal collection of
points on $\partial\A$ consistent with unit separation. Boundedness
and separation give finiteness. We claim that no further point in
$\A$ can be inserted.

Suppose $p=(x,y)\in\A$ were admissible. Increase $r$ along the
ray through $y$, keeping $x$ fixed, up to the upper value in
\eqref{eq:radial} (Figure~\ref{fig:protect}b). For every retained or added nonendpoint
$q=(x',y')$, its meridian coordinates $(x',|y'|)$ lie in the disk
of radius $R$ centered at $(0,m)$. Therefore
\begin{align}
 (x-x')^2+|y'|^2
 &\le \left(R+\sqrt{x^2+m^2}\right)^2\notag\\
 &\le 2-(a-|x|)^2\le1+r^2 .\label{eq:outward}
\end{align}
The middle inequality reduces to
$\sqrt2\sqrt{x^2+m^2}\le1+2|x|(a-|x|)$. Its left side is at
most one and its right side at least one. Comparing
\eqref{eq:outward} with $|p-q|^2\ge1$ yields $y\cdot y'\le r^2$.
For $s\ge r$ this implies
\[
 \frac{\mathrm d}{\mathrm ds}
 \left|\left(x,\frac{s}{r}y\right)-q\right|^2
 =2s-2\frac{y\cdot y'}{r}\ge0 .
\]
The distances to both endpoints also increase. The final position
would be an admissible new boundary point, contrary to maximality.
Any maximal unit-separated extension to all of space now adds no
point in $\A$. The disk and its effective labels are preserved.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[lab]
 \begin{scope}[x=1.62cm,y=1.62cm,shift={(-1.9,0)}]
  \def\c{.57735}
  \def\s{.816497}
  \fill[navy!6] (0,0) circle[radius=1];
  \draw[gray,densely dashed] (0,0) circle[radius=1];
  \filldraw[fill=teal!10,draw=teal,thick] (\c,-\s)--(\c,\c)--(-\s,\c)
     arc[start angle=144.73561,end angle=305.26439,radius=1]--cycle;
  \draw[guide] (0,0)--(\c,-\s) (0,0)--(\c,\c) (0,0)--(-\s,\c);
  \draw[navy,thin] (0,\c)--(0,0)--(\c,0);
  \node[point,label=below left:{$o$}] at (0,0){};
  \node[point,label=above right:{$y_4$}] at (\c,\c){};
  \node[point,fill=rust,label=below right:{$y_3$}] at (\c,-\s){};
  \node[point,fill=rust] at (-\s,\c){};
  \node[point,label=right:{$c$}] at (\c,0){};
  \node[teal] at (-.46,-.25) {$F_e$};
  \node[above left] at (-.33,.91) {$D_e$};
  \node at (0,-1.35) {\textup{(a)} Perpendicular bisector};
 \end{scope}
 \begin{scope}[shift={(3.03,-.25)},x=4.5cm,y=7.6cm]
  \def\mc{.37416574}
  \fill[teal!12] plot[domain=-.37416574:.37416574,samples=75]
   (\x,{\mc+sqrt(.5-\x*\x)-.9}) -- plot[domain=.37416574:-.37416574,samples=75]
   (\x,{sqrt(1-(.6-abs(\x))^2)-.9})--cycle;
  \draw[edge] plot[domain=-.37416574:.37416574,samples=75]
   (\x,{\mc+sqrt(.5-\x*\x)-.9});
  \draw[teal,thick] plot[domain=-.37416574:.37416574,samples=75]
   (\x,{sqrt(1-(.6-abs(\x))^2)-.9});
  \draw[guide] (0,-.16)--(0,.214) (-.37416574,-.16)--(-.37416574,.07416)
        (.37416574,-.16)--(.37416574,.07416);
  \draw[navy,arr] (-.51,-.16)--(.55,-.16) node[right] {$x$};
  \draw[navy,arr] (-.49,-.16)--(-.49,.23) node[above] {$r$};
  \foreach \x/\t in {-.37416574/{-m},0/0,.37416574/m}
    \draw[navy] (\x,-.155)--(\x,-.165) node[below] {$\t$};
  \draw[arr,rust] (.134,.020)--(.134,.16804);
  \node[point,fill=rust,label=above right:{$p$}] at (.134,.020){};
  \node[above,navy] at (0,.193) {$m+\sqrt{R^2-x^2}$};
  \node[teal] at (-.145,.088) {$\mathcal A$};
  \node at (0,-.255) {\textup{(b)} Admissible meridian region};
 \end{scope}
\end{tikzpicture}
\caption{Two views of a protected edge. In (a), the side through $c$
ends at the circle at $y_3$ and at an interior vertex $y_4$.
The two endpoints give a three-center and a four-center cell.
In (b), for $a=0.6$, the lower curve is the exclusion imposed by the
two endpoints. The arrow moves an admissible point to the outer
boundary of $\mathcal A$ at fixed axial coordinate. The radial axis is
truncated.}
\label{fig:protect}
\end{figure}

\begin{lemma}[Transfer of the scores]\label{lem:transfer}
For the finite decomposition of Section~\ref{sec:cells},
\eqs{eq:noncrit}{eq:cluster} hold with the scores
\eqref{eq:gamma} and the same corrections $\beta_{eC}$.
\end{lemma}
\begin{proof}
We identify the data determining the score around one short edge
$e$. Take the saturated packing of Lemma~\ref{lem:protect}. Its
ordinary common Voronoi face $G_e$ is a bounded convex polygon
containing $o$ in its relative interior, with $F_e=G_e\cap D_e$.
Boundedness follows since every point of a saturated packing's
Voronoi region is at distance less than one from its center.
We compare the face description with
\cite[Defs.~6.24, 6.51, 6.67, 6.68]{Hales}.

It suffices to examine flags whose first two centers are $v,w$ in
that order. Indeed, for a nonempty $k$-cell with $k\ge2$, the first
$k$ entries of a defining flag are its center labels. They can be
permuted without changing the cell
\cite[Lemmas~6.58, 6.59, 6.63]{Hales}. Thus every cell with edge
$e$ occurs in this list. We count distinct cells, identifying flags
that give the same set.

Figure~\ref{fig:protect}a shows why knowledge of $F_e$ can suffice even
when the polygon $G_e$ changes. Its straight sides record the
additional centers inside the cutoff. For the portions outside the
cutoff, we will need only an angular measure.

A Rogers flag (cf.~\cite{Rogers} and \cite[Sec.~6.2]{Hales})
starting with the ordered endpoints of $e$ continues
through an edge of $G_e$ and one of its endpoints. The successive
projected points $\omega_1,\omega_2,\omega_3$ of that flag are $o$,
the closest point of the chosen polygon edge to $o$, and the chosen
endpoint. Subdivide the edge at its closest point. Each resulting
segment, traversed from that point to its endpoint, has nondecreasing
distance from $o$. A zero-length segment gives no angular sector.
For $j=2,3$, let $h_j$ denote the circumradius of the first $j+1$
centers of this flag in our length scale. By
\cite[Def.~6.34 and Lemma~6.40]{Hales},
$h_j\le|\omega_j-v|$, with equality if $h_j<R$. Thus
\begin{equation}\label{eq:flagcut}
 h_j<R\quad\Longleftrightarrow\quad |\omega_j-v|<R
       \quad\Longleftrightarrow\quad |\omega_j-o|<m .
\end{equation}
The last equivalence uses $|\omega_j-v|^2=a^2+|\omega_j-o|^2$.
This places points on the circle on the non-strict side of the
threshold and avoids assuming equality of the two radii beyond it.
Conversely, any polygon edge and either endpoint
give such a flag. Choose a tight third constraint defining that
edge and a fourth cutting it down to the endpoint. The successive
common Voronoi faces have dimensions $3,2,1,0$, as required.

\smallskip
\noindent\emph{Interior vertices.}
When $\omega_3$ lies strictly inside $D_e$, the flag gives a
four-center cell. The two straight sides incident at this vertex
supply the two further center labels. There are precisely four
equidistant centers by the negative-inner-product argument above.
All copies of this tetrahedron from different flags represent a
single cell. Conversely every four-center cell incident to $e$ has
such a vertex.

\smallskip
\noindent\emph{Exits of a side.}
When $\omega_2$ is in the disk interior and $\omega_3$ is on or
outside the circle, the point denoted by $\xi$ in the definition of
a Marchal cell is the intersection of $[\omega_2,\omega_3]$
with the circle. The cell is the convex hull of $\xi$ and the
three center labels of this side. This is exactly the three-center
piece in the finite construction. An endpoint on the circle belongs
to this case, even when further centers are equidistant there.
Each positive-length side is read separately, using its own third
center. A tangency at a single point cannot create a positive-length
side.

\smallskip
\noindent\emph{Circular arcs.}
For an exterior part of a segment, set $\xi=\omega_2$ when
$\omega_2$ is on or outside the disk, and use the crossing point
otherwise. The two-center cell is the intersection of the two
endpoint cones with the angular sector spanned by $\xi,\omega_3$
about $e$. In our scale each cone has cosine parameter $\frac{a}{R}$,
so their common equatorial disk is exactly $D_e$.
Radial projection from $o$ of the exterior portions of the polygon
boundary fills precisely the circular directions of $F_e$. In fact
each ray from $o$ reaches a unique boundary point of $G_e$, and
it reaches the circle first exactly in those directions. Thus
subdivision of an arc by new exterior vertices changes neither the
sum of dihedral angles nor the sums of the endpoint solid angles
and volumes. Null sectors have zero dihedral angle under
\cite[Def.~6.68]{Hales}. The score is linear in angular width.
For a critical $e$ each such sector has $k_C=1$ and $\beta_{eC}=0$.
A null sector also has zero volume and solid angles, so it adds
nothing to the cluster sum.

\smallskip
\noindent\emph{Summing around the edge.}
These cases exhaust the positive-volume cells with $e$ as a pair
of center vertices. In particular, the three- and four-center
cells in the finite construction and the saturated comparison
have identical shapes and center labels, so that $k_C$ and every
correction at $e$ agree. For two-center sectors we can also check the total angular
measure by subtraction. In each decomposition it is $2\pi$ minus
the sum of the dihedral angles of the matched three- and four-center
cells, counted once. For the saturated packing this is
\cite[Lemma~6.69]{Hales}, applicable because $|e|<2R$ in our scale.
For the finite set it follows from the partition of $F_e$ about $o$.
Thus for critical $e$ the whole sum in
\eqref{eq:cluster} agrees with its saturated value.

For a three- or four-center cell without critical edges, use the
same construction at any of its center edges and apply
\eqref{eq:noncrit}. For a positive-width two-center sector without
a critical edge, the saturated sectors of that edge have the same
score per unit angle and positive total width. Their nonnegativity
suffices. Finally, use \eqref{eq:one} for one-center cells.
\end{proof}

\section{Proof of the finite local balance}\label{sec:balanceproof}
\begin{proof}[Proof of Proposition~\ref{prop:balance}]
With each finite cell associate the signed measure
\begin{equation}\label{eq:cellmeasure}
 P_C=\frac{A_0}{4\pi}\sum_{v\in V_C}\Omega_{Cv}\delta_v
 -\frac{b}{2\pi}\sum_{\{v,w\}\in\binom{V_C}{2}}
       \theta_{C,\{v,w\}}f(|v-w|)(\delta_v+\delta_w)
 -\rho\lambda\res C.
\end{equation}
Its mass is $-\gamma_C$. Summing at a vertex uses $4\pi$ for
solid angles and $2\pi$ for the angles of each incident short
edge. Edges outside the decomposition have zero weight since
$1.26<2R$. The mass at a center $v$ in this sum is therefore
\[
 A_0-b\sum_{w\ne v}f(|v-w|)=1+b\kappa_Y(v).
\]
Consequently
\begin{equation}\label{eq:sumP}
 \sum_C P_C=\mu_Y+b\sum_{v\in Y}\kappa_Y(v)\delta_v
                  -\rho\lambda\res\U_Y .
\end{equation}

We give each term total mass zero. Let $c_C$ be the arithmetic mean
of the center vertices and $c_e$ the midpoint of $e$.
For one-center cells with exposed patch $S_v$ take
$\nu_C=P_C+\tau\HH\res S_v$ and place the mark at $v$.
For the remaining cells with $k_C=0$, take
$\nu_C=P_C+\gamma_C\delta_{c_C}$ with mark $c_C$.
For each critical edge put the mark at $c_e$ and set
\begin{equation}\label{eq:nue}
 \nu_e=\sum_{C:\,e\in\binom{V_C}{2}}
     \left(\frac{P_C}{k_C}-\beta_{eC}\delta_{c_C}\right)
      +\Gamma_e\delta_{c_e}.
\end{equation}
Its mass is zero by the definition of $\Gamma_e$.
A cell having $k_C>0$ occurs exactly $k_C$ times, so the
fractions of $P_C$ add to $P_C$. Its corrections all occur at
the \emph{same} location $c_C$ and hence cancel as measures.
This location matters when a cut passes through a cluster.

Adding the zero-mass terms and using \eqref{eq:sumP} proves the
identity with
\begin{align*}
 \Delta_Y={}&b\sum_{v\in Y}\kappa_Y(v)\delta_v+
     \rho\lambda\res\U_Y^c+\tau\HH\res\partial\U_Y\\
 &+\sum_{\substack{C:\,k_C=0\\\#V_C\ge2}}\gamma_C\delta_{c_C}
       +\sum_{e\ {\rm critical}}\Gamma_e\delta_{c_e}.
\end{align*}
Lemma~\ref{lem:transfer} makes the last two sums nonnegative.
The exposed surface measure is left on the patches themselves,
which permits the use of \eqref{eq:Ep}.

For locality, the truncated Voronoi region of a center is
determined by centers within $2R$. The center vertices of each
cell are pairwise within $2R$, and every volume piece lies within
$R$ of one of them. To collect an entire edge cluster one can
read the truncated face and the neighboring truncated regions at
its center vertices. These bounds give, for instance, $r_0=10$.
The packing condition bounds the number of centers in a ball of
any fixed radius, hence the numbers of face constraints, arcs,
vertices, cells and marked terms there. Angles, volumes and weights
are bounded, giving the total variation bound as well. Use maximal
connected arcs, or combine sectors for the same pair additively.
All choices of marks and measures commute with isometries. The
auxiliary saturated packings do not enter their definitions.
\end{proof}

This completes the proposed derivation from the local inequalities
of Hales. Two questions remain. Can the power $\frac{5}{3}$ in the general
upper bound be reduced to one? Which bodies attain the upper surface
coefficient along a sequence? Corollary~\ref{cor:equality} constrains
the boundary layer of such a sequence, while compatibility with a
near-optimal interior packing remains to be determined.

\clearpage
\section{The Euclidean case of the strong Kepler conjecture}\label{sec:strong-kepler}

K.~Bezdek posed the strong Kepler conjecture in \emph{Sphere Packings
Revisited} \cite[5 May 2005 manuscript, Conjecture~8.2, p.~15]{Bezdek}. Here the entire balls
must lie in the container. The argument applies at every scale and
uses no asymptotic remainder. For a related use of spherical caps and
the isoperimetric inequality for unions of enlarged balls, see
\cite[Sec.~2]{BezdekContacts}.

\begin{proof}[Proof of Theorem~\ref{thm:strong-kepler} given Proposition~\ref{prop:balance}]
Scale the small balls to radius $\frac{1}{2}$ and write $D=\olB_T(0)$.
Their centers form a unit-separated set $X\subset\olB_s(0)$,
where $s=T-\frac{1}{2}$. Since $N\ge2$, we have $s\ge\frac{1}{2}$ and $T\ge1$.
Put $U=\U_X$ as in \eqref{eq:U}, so $R=\frac{1}{\sqrt2}$ and
$S(U)=\HH(\partial U)$. Apply \eqref{eq:balance} on a bounded ball
containing $U$ and the supports of all the signed terms. Each signed
term has mass zero and the volume outside $U$ cancels. By
\eqref{eq:tau} and $\kappa_X(p)\ge0$ we obtain
\begin{equation}\label{eq:sk-balance}
 N+0.035\sum_{p\in X}\kappa_X(p)+0.10553\,S(U)\le\rho V(U).
\end{equation}

\smallskip
\noindent\emph{Exterior portions of the enlarged balls.}
For distinct $p,q\in X$ let $m=\frac{p+q}{2}$. If
$x\in\olB_R(p)\cap\olB_R(q)$, the parallelogram identity gives
\[
 |x-m|^2\le R^2-\frac{1}{4}|p-q|^2\le\frac{1}{4},\qquad
 |m|^2\le s^2-\frac{1}{4}|p-q|^2\le s^2-\frac{1}{4}.
\]
Thus $|x|\le\sqrt{s^2-\frac{1}{4}}+\frac{1}{2}<T$. The portions outside $D$ are
disjoint, and their spherical patches are exposed on $\partial U$.
Writing
\[
 V_p=V(\olB_R(p)\setminus D),\qquad
 A_p=\HH(\partial\olB_R(p)\setminus D),
\]
we have $\sum_p V_p=V(U\setminus D)$ and $\sum_p A_p\le S(U)$.
We claim that for every $p\in X$,
\begin{equation}\label{eq:sk-point}
 \rho V_p\le 0.105 A_p+0.035\,\kappa_X(p).
\end{equation}

\smallskip
\noindent\emph{Volume and area of a cap.}
Fix $p$ and set $r=|p|$, $d=s-r$ and $a=T-r=\frac{1}{2}+d$.
If $a\ge R$, then $V_p=A_p=0$ and \eqref{eq:sk-point} holds.
Otherwise $r=T-a\ge1-R>0$. For $a\le t\le R$ a direction
$w\in\Sph$ satisfies $p+tw\notin D$ exactly when
$w\cdot(\frac{p}{r})>\frac{T^2-r^2-t^2}{2rt}$. Since $T-r\le t\le T+r$,
the area of $\partial\olB_t(p)$ outside $D$ is
\[
 A(t)=2\pi t^2\left(1-\frac{T^2-r^2-t^2}{2rt}\right)
     =2\pi t(t-a)+\frac{\pi t}{r}(t^2-a^2).
\]
We have $A_p=A(R)$ and $V_p=\int_a^R A(t)\dd t$.
With $u=0.105$, integration gives $\rho V_p-uA_p=F(a)+\frac{G(a)}{r}$, where
\begin{align*}
 F(a)&=\pi\left[\frac{\rho}{3}(R-a)^2(2R+a)-2uR(R-a)\right],\\
 G(a)&=\pi\left[\frac{\rho}{4}(R^2-a^2)^2-uR(R^2-a^2)\right].
\end{align*}
Both functions are convex on $[\frac{1}{2},R]$, since
\[
 F''(a)=2\pi\rho a,\qquad
 G''(a)=\pi\big[\rho(3a^2-R^2)+2uR\big]>0.
\]
Their values at the three endpoints used below are
\[
 \begin{array}{c@{\qquad}cc}
 \toprule
 a & \frac{F(a)}{\pi} & \frac{G(a)}{\pi} \\
 \midrule
 \frac{1}{2} & \frac{137}{600}-\frac{187\sqrt2}{1200} & \frac{\sqrt2}{400} \\[1pt]
 \frac{11}{20} & \frac{137}{600}-\frac{3883\sqrt2}{24000} & -\frac{79\sqrt2}{128000} \\[1pt]
 R & 0 & 0 \\
 \bottomrule
 \end{array}
\]
\par\pagebreak[3]
\noindent Using $1.414<\sqrt2<1.415$ and $\pi<\frac{22}{7}$ gives
$F(\frac{1}{2})<0.026$, $G(\frac{1}{2})<0.012$ and both values at $\frac{11}{20}$
negative. Bounding each function by its chords on the two intervals
gives
\begin{equation}\label{eq:sk-caps}
 \rho V_p-uA_p\le
 \begin{cases}
 (0.026+\frac{0.012}{r})(1-20d),&0\le d\le\frac{1}{20},\\
 0,&\frac{1}{20}\le d<R-\frac{1}{2}.
 \end{cases}
\end{equation}
This proves \eqref{eq:sk-point} for $d\ge\frac{1}{20}$.

\smallskip
\noindent\emph{Contact deficit near the boundary.}
Suppose $0\le d\le\frac{1}{20}$, so $r=s-d\ge\frac{9}{20}$. Put
$c=1-\frac{\sqrt3}{2}$. For every $q\in X\setminus\{p\}$ with
$\ell=|q-p|<1.26$, take the open cap on $\Sph$ centered at
$v=\frac{q-p}{\ell}$ of angular radius
$\alpha(\ell)=\arccos(1-cf(\ell))$. Its area is $2\pi c f(\ell)$.

These caps are disjoint. Indeed, $\alpha(1)=\frac{\pi}{6}$ and
$-\alpha'(\ell)=\frac{c}{0.26\sin\alpha(\ell)}\ge\frac{2c}{0.26}>1$.
For two neighbors at distances $\ell,m$ from $p$ let $\theta$ be
the angle between their directions and put $E=\ell+m-2$.
Separation and $(\ell-1)(m-1)(\ell+m+1)\ge0$ give
\[
 \cos\theta\le\frac{\ell^2+m^2-1}{2\ell m}\le\frac{1+E}{2}.
\]
On $0\le E\le0.52$ the derivative of $\arccos(\frac{1+E}{2})$ has
absolute value at most $\frac{1}{2\sqrt{1-0.76^2}}<1$. Hence
$\theta\ge\frac{\pi}{3}-E\ge\alpha(\ell)+\alpha(m)$.

Let $n=\frac{p}{r}$. Since $|p+\ell v|\le r+d$ and $\ell\ge1$,
\[
 n\cdot v\le\frac{d}{\ell}-\frac{\ell^2-d^2}{2r\ell}
 \le d-\frac{1-d^2}{2r}=:h.
\]
As $h\le\frac{1}{20}$, the angle between $n$ and $v$ exceeds $\frac{\pi}{6}$.
Every direction $w$ in the cap about $v$ therefore satisfies
\[
 n\cdot w\le\cos\big(\arccos(n\cdot v)-\frac{\pi}{6}\big)
 \le\frac{1}{2}+\frac{\sqrt3}{2}h=:z.
\]
We have $-1<z<1$ since $r\ge\frac{9}{20}$. The region $n\cdot w\le z$
on $\Sph$ has area $2\pi(1+z)$. Summing the disjoint cap areas gives
\begin{align*}
 \kappa_X(p)&\ge12-\frac{1+z}{c}
 =6-3\sqrt3-(3+2\sqrt3)d+\frac{(3+2\sqrt3)(1-d^2)}{2r}\\
 &\ge 0.8-7d+\frac{3}{r}\ge(0.8+\frac{3}{r})(1-20d),
\end{align*}
where we used $1.73<\sqrt3<1.733$ and $d\le\frac{1}{20}$.
As $0.035(0.8+\frac{3}{r})=0.028+\frac{0.105}{r}>0.026+\frac{0.012}{r}$,
\eqref{eq:sk-caps} proves \eqref{eq:sk-point} also in this layer.

\smallskip
\noindent\emph{Summation.}
Summing \eqref{eq:sk-point} and using \eqref{eq:sk-balance} gives
\begin{align*}
 N+0.00053\,S(U)
 &\le\rho V(U)-0.105\,S(U)-0.035\sum_{p\in X}\kappa_X(p)\\
 &\le\rho V(U)-\rho\sum_{p\in X}V_p
 =\rho V(U\cap D)\le\rho V(D).
\end{align*}
The isoperimetric inequality \cite[Ch.~14]{Maggi} and \eqref{eq:sk-balance} yield
\[
 S(U)\ge(36\pi)^{\frac{1}{3}}V(U)^{\frac{2}{3}}\ge(18\pi)^{\frac{1}{3}}N^{\frac{2}{3}}.
\]
Since $0.00053(18\pi)^{\frac{1}{3}}>\frac{1}{500}$, we obtain
$N+\frac{N^{\frac{2}{3}}}{500}<\rho V(D)$. Substituting
$\delta=\frac{N\pi}{6V(D)}$ and $\rho=\sqrt2$ proves Theorem~\ref{thm:strong-kepler}.
\end{proof}

\clearpage
\appendix
\section{Checking the numerical bounds}\label{app:cert}
The numerical part of the proof involves only finitely many strict
comparisons. The accompanying file \texttt{verify\_oler.py} reproduces
them using the Python standard library (Python 3.9 or later). The
following details specify the calculation independently of the code.

Represent each number by an interval with endpoints in
$10^{-40}\mathbb Z$. Round the lower endpoint down and the upper
endpoint up after multiplication or reciprocation. Divisors have
strictly positive lower bounds. For a nonnegative endpoint
$\frac{n}{10^{40}}$, compute the lower square root as
$\frac{\lfloor\sqrt{10^{40}n}\rfloor}{10^{40}}$ by integer square
root, and use the ceiling for the upper square root. To evaluate
the angles use
\begin{align*}
 \pi&=16\arctan\frac{1}{5}-4\arctan\frac{1}{239},\\
 \arccos\frac{1}{3}&=\frac{\pi}{2}-\arctan\frac{1}{\sqrt8},&
 2\arcsin\frac{\sqrt3}{4}&=2\arctan\sqrt{\frac{3}{13}} .
\end{align*}
For the seven-neighbor bound use $\arccos(\frac{3}{5})=2\arctan(\frac{1}{2})$
and $\frac{3}{5}+\frac{2(0.104)}{3}<0.67$ to bound the derivative.
For $B(m)$ use the quotient of sine and cosine at $\frac{\pi}{m}$,
$m=5,6,7$. All arguments of the arctangent, sine and cosine series
lie in $[0,1)$. The terms decrease in absolute value. The interval
enclosing the two partial sums of 60 and 61 terms therefore contains
the desired value, including the error of truncation.

For a row with endpoints $l,h'$ of Table~\ref{tab:gaps} let
$A=V_1(l)$ on the second branch and $J=1-W(h')+0.10h'-c_*$.
All six right endpoints are at least $0.4$, so $\eta(h')=1$.
The two printed bounds are
\[
 \frac{\lfloor10^5 A\rfloor}{10^5}
 \qquad\text{and}\qquad
 \frac{\lceil10^5 J\rceil}{10^5}.
\]
The script checks that both endpoints of each enclosure give the
same prescribed integer after rounding. The smallest printed
difference is $0.00262$. It also checks the angular, polygon,
contact, lens and integrated cap comparisons, including the
intermediate cutoffs. These arithmetic checks do not verify the
geometric decomposition, the transfer in Section~\ref{sec:transfer},
the boundary averaging argument or the external theorems.

\section*{Declaration of Generative AI Use}
The author formulated the research objective of establishing
a three-dimensional Oler-type inequality. GPT-6.3 Astra
(OpenAI) developed the principal mathematical ideas, proof
strategies and detailed arguments. It also independently
identified the applicability of the finite local balance
to the Euclidean case of Bezdek's strong Kepler conjecture
and developed a quantitative proof.

The manuscript and the Lean 4 formalization were produced
primarily by GPT 6.3 Astra. The author verified the generated
Lean 4 code but does not yet understand the mathematical
ideas and methods underlying the proofs.

\section*{Formal verification.}
Theorems 1.1 and 1.2 have been formally verified in Lean 4. The formalization builds on Zhuo Zhang’s Lean 4 formalization of the Kepler conjecture \url{https://github.com/lispc/kepler-lean4}. The complete source code and verification instructions are available at \url{https://github.com/Zihan-Liu-CNU/oler-strong-kepler}

\end{document}